\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=.96in,bottom=.95in,headheight=16pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{xcolor,microtype,fancyhdr}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{accent}{HTML}{085F64}
\definecolor{ink}{HTML}{152C42}
\definecolor{muted}{HTML}{40556A}
\definecolor{faded}{HTML}{ACC4C7}
\definecolor{link}{HTML}{175586}
\definecolor{rust}{HTML}{984320}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=accent,
  pdftitle={Signed versus magnitude-only messages for toric-code recovery under Gaussian position measurements},
  pdfauthor={Rui Hao},pdfsubject={Quantum error correction and classical communication costs},
  bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true,
  pdfdisplaydoctitle=true}
\fancypagestyle{firstpage}{\fancyhf{}
 
 \fancyfoot[L]{}
 \fancyfoot[R]{\small\sffamily\color{ink}\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-3.0ex \@plus -.8ex \@minus -.3ex}{1.2ex \@plus .3ex}%
 {\normalfont\Large\sffamily\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.35ex \@plus -.55ex \@minus -.25ex}{.85ex \@plus .25ex}%
 {\normalfont\large\sffamily\bfseries\color{accent}}}
\renewcommand{\tagform@}[1]{\maketag@@@{\small\color{muted}(#1)}}
\makeatother
\setlist{leftmargin=1.65em,itemsep=.26em,parsep=0pt,topsep=.32em}
\allowdisplaybreaks[1]
\newtheoremstyle{preprint}{6pt plus 2pt}{6pt plus 2pt}{\normalfont}{}%
 {\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{example}[theorem]{Example}
\newcommand{\topic}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Frob}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\trn}[1]{\lVert #1\rVert_1}
\newcommand{\opn}[1]{\lVert #1\rVert_{\op}}
\newcommand{\calS}{\mathcal S}
\newcommand{\calG}{\mathcal G}
\newcommand{\calN}{\mathcal N}
\newcommand{\calH}{\mathcal H}
\newcommand{\calF}{\mathcal F}

\newcommand{\calT}{\mathcal T}
\newcommand{\pos}{\mathrm{pos}}
\newcommand{\poly}{\lesssim_{\!L}}
\newcommand{\fid}{\mathfrak f}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\hbin}{h_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\supsmall}{n^{-\omega(1)}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{DOI~\texttt{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv~\texttt{#1}}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{front}
\noindent{\footnotesize\sffamily\bfseries\color{accent}QUANTUM INFORMATION THEORY}\hfill
{\footnotesize\sffamily\color{muted}27 December 2026}
\par\vspace{1.05em}
{\noindent\sffamily\bfseries\color{ink}\fontsize{20.5}{24.2}\selectfont
Signed versus magnitude-only messages\\
for toric-code recovery\\under Gaussian position measurements\par}
\vspace{.82em}
\noindent{\large\bfseries Rui Hao}
\par\vspace{1em}
\noindent{\bfseries\color{accent}Abstract.}\enspace
A classical encoder observes the positions of Gaussian pointers coupled to the
horizontal edges of an \(n\times n\) toric code. A quantum receiver gets the
entire postmeasurement system and one fixed-length message per block. Both message classes use the same measurement instrument.
For a squared displacement-to-noise ratio of \(\tfrac32\ln n\), we show that
retaining relative signs can save at least \(19/12\) in the coefficient of
\(n\log_2 n\) transmitted bits. A signed protocol with coefficient \(3\)
achieves quantum capacity tending to one qubit per block. Every encoder
that uses only the magnitudes needs coefficient at least \(55/12\) even to
keep capacity bounded away from zero, and this cost also suffices for
capacity tending to one. The signed protocol uses three selected edges
per row and a coherent rotation within each parity sector. The magnitude
converse reduces the physical channel to parity prediction and allows
arbitrary randomized encoding across rows. A separate matrix estimate
gives a lower bound of \(7/4\) for unrestricted position messages. The exact
unrestricted coefficients remain open.
\par\medskip
\noindent{\footnotesize\sffamily\color{muted}%
No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par}
\vspace{.28em}
{\color{faded}\hrule height .5pt}
\section{Introduction}\label{sec:intro}
A continuous measurement leaves two resources at the receiver's disposal
if a record can be sent. The physical system still carries quantum
amplitudes. The record can specify a recovery operation on those amplitudes.
The cost of specifying this operation depends on which features of the
record the encoder retains.

We study one logical qubit of a toric code with a fixed, local Gaussian
position measurement. The magnitudes of the positions determine a set of
classical error probabilities after signs are averaged out. Keeping the
signs preserves a different option. The receiver can combine complementary
errors coherently before reading a syndrome. We quantify the resulting
difference in classical communication, allowing even the magnitude encoder
to use arbitrary joint processing of the whole block.

\subsection{Resources and main result}\label{sec:resources}
Put \(L=\ln n\) and \(r=\sqrt{3L/2}\). Only horizontal edges couple to
pointers. In units of the position standard deviation, the conditional
readout on a physical \(Z\)-eigenstate of sign \(s\) is \(rs+G\), with
\(G\) standard normal. Section~\ref{sec:channel} specifies the amplitudes
and the encoding isometry. The second logical \(Z\)-eigenvalue is fixed.

The encoder sees all \(n^2\) positions \(z\) of one block and draws one label
\(Y\) from a measurable kernel \(f_y(z)\ge0\), \(\sum_y f_y(z)=1\), with at
most \(M_n\) labels.
Its cost is \(b_n=\lceil\log_2 M_n\rceil\), including any failure label.
The receiver has the label, all physical qubits after the measurement, and
local ancillas prepared independently of the record. There is no free side
information, classical or quantum. The message cost includes any
transmitted magnitudes, positions or symmetry-orbit data. There is no
postselection.

For each \(n\), let \(Q_n\) be the unassisted quantum capacity, in qubits per
use, of this channel from the logical qubit to the receiver. Quantum codes
may span independent repetitions of this channel. Each repetition produces
its label separately. Let \(\mathsf F\) allow all position kernels and let
\(\mathsf M\) require \(f_y(z)\) to depend only on the coordinatewise
magnitudes \(|z|\). Both classes allow arbitrary quantum decoding. For a
class \(\mathcal C\) write
\begin{equation}\label{eq:cost}
 C_{\pos}(\mathcal C)=
 \inf_{\liminf Q_n>0}\limsup_{n\to\infty}\frac{b_n}{n\log_2 n},
 \qquad
 C_{\to1}(\mathcal C)=
 \inf_{Q_n\to1}\limsup_{n\to\infty}\frac{b_n}{n\log_2 n},
\end{equation}
where the infima range over sequences in \(\mathcal C\).

\begin{theorem}[Communication costs]\label{thm:main}
At \(r^2=\tfrac32\ln n\),
\begin{align}
 C_{\pos}(\mathsf M)&=C_{\to1}(\mathsf M)=\frac{55}{12},
 \label{eq:magcost}\\
 \frac74&\le C_{\pos}(\mathsf F)\le C_{\to1}(\mathsf F)\le3 .
 \label{eq:fullcost}
\end{align}
In particular,
\begin{equation}\label{eq:separation}
 \boxed{\displaystyle C_{\pos}(\mathsf M)-C_{\to1}(\mathsf F)
 \ \ge\ \frac{55}{12}-3=\frac{19}{12}.}
\end{equation}
Both upper bounds use deterministic encoders and have overhead
\(O(n\log_2 L)\) bits. For either class, along any subsequence on which the
limsup of the normalized cost is strictly below the stated lower bound,
capacity tends to zero. In \(\mathsf F\) there is an absolute \(K\) such that
\begin{equation}\label{eq:strong}
 b_n\le \tfrac74 n\log_2 n-K n\log_2 L
 \quad\Longrightarrow\quad Q_n=\supsmall .
\end{equation}
Here \(\supsmall\) denotes decay faster than every fixed inverse power.
\end{theorem}

The saving in~\eqref{eq:separation} compares a stronger performance target
for signed readouts with a weaker target for magnitudes. Neither equality
at \(3\) in~\eqref{eq:fullcost} nor a gap between its two middle quantities
follows. Section~\ref{sec:restricted} gives sharper bounds under explicit
restrictions on the receiver.

\subsection{Mechanism and relation to prior work}\label{sec:context}
For each of three selected coordinates write \(t_i=\tanh(rz_i/2)\).
In a parity sector, a one-edge amplitude \(t_i\) and its complementary
two-edge amplitude \(t_jt_k\) occur in the same Walsh coordinate. The
receiver can rotate the vector of pair products into the constant
coordinate using a coarse estimate of \(t\). The products use relative
signs. Simultaneously reversing the three signs leaves the rotation
unchanged. Once the signs have been averaged out, the receiver faces
two complementary classical error patterns per row. A count of rare
coordinates needed for reliable parity prediction then gives the larger
coefficient \(55/12\).

The code uses the toric-code construction of Kitaev and its description
by noncontractible cycles \cite{Kitaev,DKLP}. The real Gaussian
von Neumann instrument is standard \cite[Sec.~V.C]{Dressel}. Classical
feedback from a measured environment and optimal polar corrections for
a fixed Kraus decomposition were analyzed by Gregoratti and Werner
\cite[Prop.~4]{Gregoratti}. Environment-assisted capacity can also be
studied with a helper who chooses a measurement \cite{Winter}. Here the
instrument is fixed, and a label generally groups many different Kraus
operators. Measurement compression provides rates for simulating
measurements under specified resource constraints \cite{Wilde}. Our
criterion is the capacity of a specified encoded channel after
classical compression.

Soft information has been used to improve surface-code decoding
\cite{Pattison}. Hanisch, Het\'enyi, and Wootton studied finite precision
in soft decoding of repetition codes \cite{Hanisch}. Niwa and Lee
analyzed coherent information of CSS codes under decoherence
\cite{Niwa}. We compare whole-block message budgets while retaining the
physical output. The two converse arguments account for different
features of that output. A bounded martingale handles joint magnitude
messages in Section~\ref{sec:magnitude}. For the unrestricted converse
in Section~\ref{sec:full}, every unprocessed row can serve as a quantum
auxiliary system. The estimates in Appendices~\ref{sec:gram}--\ref{sec:layers}
are uniform in its dimension.

\section{The encoded measurement channel}\label{sec:channel}
\subsection{A physical basis for the row decomposition}
Take \(n\ge3\). Label vertices of a square torus by \((j,i)\) modulo \(n\).
Each edge carries a qubit. In the joint \(Z\) basis let \(s_{ji}\) label the
edge to \((j,i+1)\) and \(a_{ji}\) the edge to \((j+1,i)\). Flatness around each
plaquette gives
\begin{equation}\label{eq:plaquette}
 a_{j,i+1}=s_{ji}s_{j+1,i}a_{ji}.
\end{equation}
All horizontal row products must therefore agree. Denote their common
value by \(b\in\{+1,-1\}\), and fix the vertical cycle product to \(+1\).
For any admissible horizontal array, choose \(a_{j,1}\) subject only to
\(\prod_j a_{j,1}=1\). Equation~\eqref{eq:plaquette} propagates this
choice consistently, giving \(2^{n-1}\) vertical completions. The
normalized equal superposition over these completions defines one
physical vector per horizontal array. Distinct arrays give orthogonal
vectors.

The equal superposition over all arrays with fixed cycle products is
invariant under every star flip and has all plaquette eigenvalues \(+1\).
It gives the logical basis vector \(\ket{b}_{\rm log}\). Identifying the
completion vectors isometrically with the horizontal arrays gives the
tensor product of uniform row states of parity \(b\). Each row sector
has dimension \(d=2^{n-1}\). This identification acts on the physical
system alone. It needs no pointer outcomes. It also intertwines the
horizontal \(Z\) observables with the coordinate signs.

\subsection{From the pointer to a trace norm}
A real Gaussian pointer of position variance one has wavefunction
\(\gamma(z)^{1/2}\), where \(\gamma\) denotes the standard normal density.
Use the translation \(\exp(-irZ\otimes P)\) with \(\hbar=1\) and read
position. On an edge of sign \(s\), the Kraus amplitude is
\(\sqrt{\gamma(z-rs)}\). Use the probability measure and single-site
functions
\begin{equation}\label{eq:base}
 c=e^{-r^2/2}=n^{-3/4},\qquad
 \mu(\dd z)=c\cosh(rz)\gamma(z)\dd z,\qquad
 h=\tanh(rz),\quad v=\sech(rz).
\end{equation}
Relative to \(\mu\) the amplitude is \(\sqrt{1+sh}\). We will use
\begin{equation}\label{eq:moments}
 \E_\mu v=c,\qquad \eta:=\E_\mu v^2\asymp c/r,\qquad
 \E_\mu h=0,\qquad
 \Prob_\mu\{|h|\le x\}\le Ccx/r\quad(0\le x\le1/2).
\end{equation}
For the second estimate substitute \(u=rz\) and integrate
\(\sech(u)\gamma(u/r)\). The last estimate follows by restricting
\(|u|\le\atanh x\). Here and below \(C\) denotes a finite absolute
constant whose value may change.

For one row set
\begin{equation}\label{eq:psi}
 \psi_b(z)_s=d^{-1/2}\prod_{i=1}^n\sqrt{1+s_i h_i},
 \qquad \prod_i s_i=b,\qquad
 \norm{\psi_b(z)}^2=1+b\prod_i h_i.
\end{equation}
Use the same letter \(z\) for a row or for the entire block when the
domain is clear. With \(\Psi_b=\bigotimes_j\psi_b(z^{(j)})\), the channel is
\begin{equation}\label{eq:channel}
 \calN_n(\ket b\!\bra{b'})
 =\sum_y\ket y\!\bra y\otimes\E\big[f_y(z)\ket{\Psi_b}\!\bra{\Psi_{b'}}\big],
 \qquad \E=\E_{\mu^{\otimes n^2}} .
\end{equation}
The amplitudes already incorporate the likelihood. In particular, the
product reference measure in~\eqref{eq:channel} carries no further
input-dependent weight. Define the cross operators and their total norm by
\begin{equation}\label{eq:S}
 B_y=\E\big[f_y(z)\ket{\Psi_+}\!\bra{\Psi_-}\big],
 \qquad \calS=\sum_y\trn{B_y}.
\end{equation}
We use unnormalized Schatten norms, including the trace norm
\(\trn{\cdot}\) and the Frobenius norm \(\Frob{\cdot}\).

\begin{lemma}[Capacity and coherence]\label{lem:capacity}
Let \(\hbin\) be binary entropy in bits. Then \(0\le\calS\le1\) and
\begin{equation}\label{eq:capacity}
 1-\hbin\big((1-\calS)/2\big)\le Q_n\le \hbin(\calS/2).
\end{equation}
The minimum entanglement infidelity for the maximally mixed logical
input and one use is \((1-\calS)/2\). In particular,
\(\liminf Q_n>0\) is equivalent to \(\liminf\calS>0\), and
\(Q_n\to1\) is equivalent to \(\calS\to1\).
\end{lemma}
\begin{proof}
The two logical basis outputs have orthogonal supports. In each flag,
send their singular bases for \(B_y\) isometrically to a common auxiliary
basis with separate logical labels. Tracing out the auxiliary system
preserves the populations and multiplies the coherence by \(\calS\).
This realizes a qubit dephasing channel. The entanglement fidelity is
\((1+\calS)/2\). For any recovery each of the two population terms in
the fidelity is at most one and the cross term is bounded by \(\calS\),
by duality against a contraction. The uniform input to the recovered
channel gives the lower bound in~\eqref{eq:capacity} by the coding
theorem \cite[Prop.~7]{Devetak}.

In a Stinespring dilation, let \(\rho_b\) be the two environment states.
The trace norm of the partial cross operator of two pure vectors equals
the root fidelity \(\fid(P,Q)=\trn{\sqrt P\sqrt Q}\) of their reductions
on the opposite side. This follows by polar decomposition of the two
coefficient matrices. Thus \(\fid(\rho_+,\rho_-)=\calS\le1\).
Orthogonality at the receiver implies that dephasing any string of
logical inputs leaves the environment unchanged and pinches the
receiver's state, so it cannot decrease coherent information. For a
classical string \(B^m\), purity conditional on the string gives coherent
information \(H(B^m\mid E^m)\le\sum_j H(B_j\mid E_j)\) by strong
subadditivity. The regularized formula \cite{Devetak} therefore permits
an upper bound uniform over the single-use prior.

For positive matrices \(P,Q\), the minimum of
\(\sum_k\sqrt{p_kq_k}\) over measurements with output masses \(p_k,q_k\)
is \(\fid(P,Q)\) \cite{FuchsCaves,Watrous}. The lower inequality follows
from polar decomposition and Cauchy--Schwarz. For \(P>0\), measure the
spectral projections of \(P^{-1/2}\sqrt{P^{1/2}QP^{1/2}}P^{-1/2}\),
which sends \(P\) to \(Q\) by congruence. A limit on the joint support
handles singular \(P\). Apply this to \(\rho_+,\rho_-\). With prior \(\pi\)
the resulting decision error is at most
\[
 \sum_k\min\{\pi p_k,(1-\pi)q_k\}
 \le\sqrt{\pi(1-\pi)}\,\calS\le\calS/2 .
\]
Data processing and binary Fano give the upper bound. The argument
does not require a symmetry of the label kernel.
\end{proof}

\section{A signed protocol with coefficient three}\label{sec:signed}
\subsection{Selection and fixed-length coding}
For an individual readout put \(t=\tanh(rz/2)\). Its density under
\(\mu\) is
\begin{equation}\label{eq:t-density}
 \frac{2c}{r\sqrt{2\pi}}\,
 \frac{1+t^2}{(1-t^2)^2}
 \exp\!\left(-2\atanh^2(t)/r^2\right),\qquad -1<t<1 .
\end{equation}
Choose a threshold \(a_n\) and a grid spacing \(\Delta\) by
\begin{equation}\label{eq:grid}
 a_n=n^{-1/4}L^2,\qquad \Delta=n^{-1/4}L^{-3}.
\end{equation}
In this section write \(a=a_n\). Scan the edges of each row in a fixed
order and select the first three hits \(|t|\le a\). If any row has fewer
than three hits, send a block failure label. Otherwise send the three
indices in each row and the integers determining
\(x_i=\Delta\sgn(t_i)\lfloor |t_i|/\Delta\rfloor\) on those edges. Then
\begin{equation}\label{eq:signed-alphabet}
 M_n\le 1+\left[\binom n3(2\lfloor L^5\rfloor+1)^3\right]^n .
\end{equation}
The hit probability is \(\Theta(ca/r)\) by~\eqref{eq:t-density}, so
the row count has mean \(\Theta(L^{3/2})\). The hit test is even in \(z\).
Its probability is the same for either physical sign. Thus the hit
indicators are independent with this law for any logical input, as can
also be seen by integrating the single-edge effects. The row failure
probability \(p_f\) is at most \(\exp(-\Omega(L^{3/2}))\). We make no
independence assumption about the signed label and the logical input.

\subsection{Coherent recovery from the reported values}
On a failure the receiver dephases the logical qubit in its \(Z\) basis
by reading the logical sector and emitting that basis state. On success
copy the other \(n-3\) physical signs of each row to an auxiliary register.
Write \(s\) for this string, and \(s'_1,s'_2,s'_3\) for the selected signs.
Their product is \(\ell=b\prod_i s_i\). Within each four-dimensional
sector use the normalized Walsh basis specified by the functions
\(1,s'_1,s'_2,s'_3\). The identities
\[
 \sqrt{1+s'_i h_i}=\frac{1+s'_i t_i}{\sqrt{1+t_i^2}},\qquad
 s'_j s'_k=\ell s'_i\quad(\{i,j,k\}=\{1,2,3\})
\]
give the column on the selected edges,
\begin{equation}\label{eq:column}
 \begin{aligned}
 p_\ell&=(A+\ell B)/D,\qquad D^2=\prod_{i=1}^3(1+t_i^2),\\
 A&=(1,t_1,t_2,t_3)^\top,\qquad
 B=(t_1t_2t_3,t_2t_3,t_1t_3,t_1t_2)^\top .
 \end{aligned}
\end{equation}
The \(A\) and \(B\) amplitudes share the same syndrome coordinates.
Measuring them now would destroy coherence between the constant and
nonconstant coordinates needed for the rotation.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.985cm,y=.94cm,
   every node/.style={font=\small},edge/.style={draw=muted,line width=.8pt},
   hit/.style={draw=accent,line width=2.8pt},
   lab/.style={font=\footnotesize\sffamily\bfseries,text=accent},
   pathline/.style={draw=muted,line width=.6pt,->,>=stealth}]
 \node[lab,anchor=west] at (.05,4.00) {A single physical row};
 \foreach \i in {0,...,8}{
   \draw[edge] (.35+1.54*\i,3.12)--(.35+1.54*\i+1.54,3.12);
 }
 \foreach \i/\j in {1/1,4/2,7/3}{
   \draw[hit] (.35+1.54*\i,3.12)--(.35+1.54*\i+1.54,3.12);
   \node[anchor=south,text=accent] at (1.12+1.54*\i,3.17) {\(i_{\j}\)};
 }
 \foreach \i in {0,...,9}{
  \fill[white] (.35+1.54*\i,3.12) circle(2.1pt);
  \draw[draw=muted,line width=.8pt] (.35+1.54*\i,3.12) circle(2.1pt);
 }
 \node[anchor=east,font=\footnotesize\sffamily,text=muted] at (14.36,4.00)
 {Three selected edges};
 \foreach \i/\t in {1/1,4/2,7/3}{
   \draw[pathline] (1.12+1.54*\i,2.98) -- (1.12+1.54*\i,2.52);
   \node at (1.12+1.54*\i,2.26) {\(t_{\t}\mapsto x_{\t}\)};
 }
 \draw[draw=faded] (.1,1.86)--(14.35,1.86);
 \node[lab] at (2.3,1.48) {One Walsh coordinate};
 \node at (2.3,.82) {\(\displaystyle t_1+\ell\,t_2t_3\)};
 \draw[pathline] (4.22,.82)--(5.32,.82);
 \node[lab] at (7.2,1.48) {Rotation term};
 \node at (7.2,.82) {\(\displaystyle -\ell\,x_2x_3\)};
 \draw[pathline] (9.04,.82)--(10.14,.82);
 \node[lab] at (12.38,1.48) {Leading residual};
 \node at (12.38,.82) {\(\displaystyle \ell\,(t_2t_3-x_2x_3)\)};
 \node[anchor=west,font=\footnotesize\sffamily,text=muted] at (.1,.11)
 {The same rotation acts on all three nonconstant coordinates.};
\end{tikzpicture}
\caption{Three selected edges of a row, drawn with the periodic seam cut.
The two amplitudes in a nonconstant Walsh coordinate differ in their parity
dependence. The controlled rotation uses the signed pair product to
cancel the leading parity-dependent part. The diagram omits the common
normalization and higher-order terms.}\label{fig:rotation}
\end{figure}

For a three-vector \(x\) define \(m(x)=(x_2x_3,x_1x_3,x_1x_2)^\top\).
Set \(w=m(x)\), \(u=\norm w^2/4\), and apply the real rotation
\begin{equation}\label{eq:rotation}
 R_\ell=
 \begin{pmatrix}
 (1-u)/(1+u)& \ell w^\top/(1+u)\\
 -\ell w/(1+u)&I-ww^\top/(2(1+u))
 \end{pmatrix}.
\end{equation}
Indeed \(R_\ell=(I-\ell G/2)(I+\ell G/2)^{-1}\) for the skew-symmetric
matrix \(G=\left(\begin{smallmatrix}0&-w^\top\\w&0\end{smallmatrix}\right)\).
The control \(\ell\) is coherent. For each fixed \(s\) the receiver maps
the two sectors to the two logical labels and the same auxiliary basis,
keeping \(s\) and the rotated four-dimensional coordinate in the
auxiliary output. The common logical sign across all rows is then
decoded isometrically to a single qubit. One may enlarge the auxiliary
space and extend these isometries on the unused subspace. Discarding
the auxiliaries gives a trace-preserving physical operation. Figure~\ref{fig:rotation}
illustrates the cancellation.

For \(v_* =m(t)\), multiplication gives
\begin{equation}\label{eq:halfdiff}
 \frac{D}{2}(R_+p_+-R_-p_-)=
 \begin{pmatrix}
 ((1-u)t_1t_2t_3+w^\top t)/(1+u)\\[2pt]
 v_*-w+\big((u-w^\top v_*/2)/(1+u)\big)w
 \end{pmatrix}.
\end{equation}
The top entry is \(O(a^3)\). The bottom three entries equal \(v_*-w\)
up to \(O(a^6)\), with \(\norm{v_*-w}\le2\sqrt3\,a\Delta\). Since
\(\norm{p_+}^2+\norm{p_-}^2=2\), the real cross factor is \(1-2e\), where
\begin{equation}\label{eq:lrow}
 e=\tfrac14\norm{R_+p_+-R_-p_-}^2\le C(a^6+a^2\Delta^2).
\end{equation}
For fixed positions, the two columns contribute the common weight
\(2^{-(n-3)}\prod_i(1+s_i h_i)\) on the other edges. These weights sum to
one over \(s\). Interchanging the sector order leaves the real cross
factor unchanged, so \(1-2e\) is the entire successful row contribution.
This also proves that the other edges may be read first in this protocol.

Let \(\bar e\) be the conditional mean of \(e\) given row success under
the reference measure. The coherence of the specified recovered channel
is exactly \([(1-p_f)(1-2\bar e)]^n\). Thus its entanglement infidelity
is bounded by
\[
 \tfrac12 n p_f+ Cn(a^6+a^2\Delta^2)
 \le \tfrac12 n p_f+C(n^{-1/2}L^{12}+L^{-2})=o(1).
\]
Lemma~\ref{lem:capacity} and~\eqref{eq:signed-alphabet} prove the
upper bound \(3\) in~\eqref{eq:fullcost}.

\subsection{The leading error of this quantizer}\label{sec:quantizer}
For the equal triple \(t_i=a\), omitting the rotation gives
\(e=(3a^4+a^6)/(1+a^2)^3\). With exact angles \(x=t\),
\eqref{eq:halfdiff} gives \(e\sim16a^6\) for this triple. On the actual
grid, \(a^2\Delta^2/a^6=\sqrt n/L^{14}\to\infty\). For example, take all
three \(t_i=(\lfloor a/\Delta\rfloor-1/2)\Delta\). Each is rounded down by
\(\Delta/2\), and~\eqref{eq:halfdiff} gives \(e\sim3a^2\Delta^2\).
Thus the grid prevents a uniform sixth-order error estimate.

\begin{proposition}[Entanglement infidelity of the specified recovery]\label{prop:grid}
For the first three hits, rounding toward zero in~\eqref{eq:grid}, and the
recovery~\eqref{eq:rotation} with the stated failure rule, the maximally
mixed logical input has entanglement infidelity
\begin{equation}\label{eq:infidelity}
 \eps_{\rm grid}\sim\frac{25}{24(\ln n)^2}.
\end{equation}
\end{proposition}
\begin{proof}
Given the hit pattern, the three selected \(t_i\)'s are independent
draws from the normalized density on \([-a,a]\). The law is the same
for each successful pattern. Set \(T_i=t_i/a\) and
\(U_i=(t_i-x_i)/\Delta\). Their joint law converges to that of
\((S_i V_i,S_i W_i)\), where \(S_i\) is a fair sign and \(V_i,W_i\) are
independent uniform variables on \([0,1]\), independent of \(S_i\).
Indeed~\eqref{eq:t-density} differs from a constant by a relative
\(O(a^2)\) on the hit interval. A Riemann sum on the positive half with
mesh \(\Delta/a\) gives the two uniform variables, and the last incomplete
cell has mass \(O(\Delta/a)\). All rescaled variables are bounded.

For \(j\ne k\),
\[
 \frac{t_jt_k-x_jx_k}{a\Delta}
   =T_jU_k+T_kU_j-(\Delta/a)U_jU_k.
\]
In~\eqref{eq:halfdiff} the top entry divided by \(a\Delta\) is
\(O(a^2/\Delta)=o(1)\), the bottom remainder is negligible on the same
scale, and \(D\to1\) uniformly. Taking second moments yields
\[
 \frac{\bar e}{a^2\Delta^2}\longrightarrow
 3\left(2\cdot\frac13\cdot\frac13+2\left(\frac14\right)^2\right)
 =\frac{25}{24}.
\]
Now \(na^2\Delta^2=L^{-2}\) and \(np_f=\supsmall\). Expanding
\(\eps_{\rm grid}=\{1-[(1-p_f)(1-2\bar e)]^n\}/2\) proves the claim.
\end{proof}
Equation~\eqref{eq:infidelity} is specific to this protocol. It gives
neither an optimal-distortion converse nor the capacity deficit.

\section{The exact cost of magnitude messages}\label{sec:magnitude}
The map \(|z|\mapsto v=\sech(rz)\) is one-to-one. Write \(V_j\)
for all \(v\)'s in row \(j\), and \(V=(V_1,\ldots,V_n)\).
The magnitude restriction is precisely that \(Y\) be generated from \(V\).

\subsection{A hidden parity in the physical output}\label{sec:hidden}
Conditional on \(V\), average the signs of the readouts under the
reference measure. The diagonal multipliers \(1\pm h\) average to one
and the off-diagonal multiplier is \(v\). The channel is therefore a
product of Pauli \(Z\) errors conditional on \(V\). Use error signs
\(D_{ji}\in\{+1,-1\}\), with \(-1\) denoting an error and
\(\E[D_{ji}\mid V]=v_{ji}\).

In sector \(b\) a row error pattern acts on the uniform state by the
character \(\prod_{i:D_{ji}=-1}s_i\). Two such vectors are orthogonal
unless the patterns coincide or are complements. Complementation
multiplies the character by \(b\). Thus a row syndrome specifies the pair
\(\{D_j,-D_j\}\) and the parity of the row complementations determines the
logical phase. At fixed syndrome and label the two logical phase classes
contribute opposite multiples of the same rank-one cross operator.
Different syndromes occupy orthogonal spaces on both sides. Their
absolute differences therefore add exactly in~\eqref{eq:S}.

Introduce independent fair signs \(O_j\), independent also of the channel,
and define
\begin{equation}\label{eq:orientation}
 X_j=O_jD_j,\qquad X=(X_1,\ldots,X_n),\qquad P=\prod_{j=1}^n O_j.
\end{equation}
Given the syndromes, \(X\) chooses a uniform representative of each pair,
independently of the actual errors. In this representation the logical
phase is \(P\). The preceding calculation gives
\begin{equation}\label{eq:predict}
 \calS=\E\big|\E[P\mid X,Y]\big|.
\end{equation}
These variables describe the physical trace norm. They supply no
additional observation to either party.

\subsection{Five reported indices suffice}\label{sec:five}
In each row scan the first \(\min(n,\lceil n^{11/12}L^3\rceil)\) sites for
hits \(|rz|\le n^{-1/6}/L\). Report the first five hit indices in each
row, using a failure label if necessary. The mean count per row is
\(\Theta(L^{3/2})\), by~\eqref{eq:base}. The probability of any failure
tends to zero. Given the hit pattern, errors on the selected sites are
independent and each has probability
\((1-\E[v\mid\text{hit}])/2\le n^{-1/3}/(4L^2)\).
Here \(1-\sech x\le x^2/2\). For each syndrome choose the candidate
with fewer errors on the five sites. The probability that any row has
three or more errors there is \(O(L^{-6})\). Recovery on failure can
simply dephase. It follows that \(\calS\to1\), at cost
\[
 b_n\le 5n\log_2\lceil n^{11/12}L^3\rceil+O(n)
      =\tfrac{55}{12}n\log_2 n+O(n\log_2 L).
\]

\subsection{A one-row event for every odd decision function}
In this subsection omit the row index. Put \(w_i=\sqrt{1-v_i^2}=|h_i|\)
and set
\begin{equation}\label{eq:mag-typ}
 d_{\rm m}=n^{-1/4}L^{1/4},\qquad e_{\rm m}=\sqrt L/n,\qquad
 \mathcal B=\{\min_i w_i\ge d_{\rm m}\}.
\end{equation}
By~\eqref{eq:moments}, \(\Prob(\mathcal B^c)=O(L^{-1/4})\).
For any odd function \(g:\{\pm1\}^n\to[-1,1]\), meaning
\(g(-x)=-g(x)\), let \(Tg(v)=\E[g(D)\mid V=v]\) under the product
error law. This definition of \(T\) is kept fixed when conditioning on \(X\).

\begin{lemma}[Rare reliable prediction]\label{lem:rare}
For every fixed \(\zeta>0\) and all sufficiently large \(n\),
\begin{equation}\label{eq:rare}
 \sup_{x,g}\Prob\!\left(\mathcal B,\ |Tg(V)|\ge1-e_{\rm m}
                      \ \middle|\ X=x\right)
 \le n^{-55/12+\zeta}.
\end{equation}
\end{lemma}
\begin{proof}
Fix \(X=x\) and then \(O=o\). The \(v_i\)'s remain independent with
density ratios \((1+ox_i v_i)/(1+ox_i c)\le3\) relative to their
unconditional laws. Call this product reference law \(\pi\).
Under \(\pi\),
\begin{equation}\label{eq:tilt}
 \E_\pi v_i\le3c,\qquad
 \Prob_\pi(w_i\le u)\le Ccu/r\quad(0<u\le1/2).
\end{equation}
A uniform bound under either orientation suffices for their mixture.

\topic{Extracting a fixed coordinate}
Let \(\nu\) be obtained by conditioning \(\pi\) on an event of probability
at least \(n^{-6}\) and projecting onto some remaining coordinates. Denote
the corresponding product marginal also by \(\pi\). If an odd function
\(g'\) on those coordinates, bounded by one, satisfies
\(\E_\nu|Tg'|\ge1/2\), then some remaining index satisfies
\begin{equation}\label{eq:fixed}
 a_i:=\E_\nu v_i\ge c_*>0
\end{equation}
for a constant independent of the function, event, and number of
remaining coordinates.

To prove this, write \(v_S=\prod_{i\in S}v_i\). The Walsh expansion of
\(g'\) has zero constant coefficient and squared coefficient sum at most
one. Taking absolute values of coefficients before Cauchy--Schwarz,
and using independent \(v,v'\sim\nu\), gives
\begin{align}
 \tfrac14\le(\E_\nu|Tg'|)^2
 &\le\sum_{S\ne\varnothing}(\E_\nu v_S)^2
 =\E_{\nu^2}\left[\prod_i(1+v_iv'_i)-1\right]\notag\\
 &\le \E_{\nu^2}(e^J-1),\qquad J=\sum_i v_iv'_i .
 \label{eq:collision}
\end{align}
Under \(\pi^2\), the chord bound for the exponential on \([0,1]\) and
independence give
\(\E_{\pi^2}\exp(LJ/4)\le\exp(9nc^2n^{1/4})\).
The density of \(\nu^2\) is at most \(n^{12}\) relative to \(\pi^2\).
Thus the contribution from \(J>64\) in~\eqref{eq:collision} is at most
\(n^{12}e^{-64(L/4-1)}\exp(9nc^2n^{1/4})=o(1)\).
The other part is at most \(e^{64}\sum_i a_i^2\), so the sum of squares
has a fixed positive lower bound.

Use natural logarithms for relative entropy. Its chain rule and data
processing give
\[
 6L\ge D(\nu\Vert\pi)\ge\sum_i D(\nu_i\Vert\pi_i)
       \ge\sum_i D_{\rm bin}(a_i\Vert\E_\pi v_i).
\]
The last channel takes a Bernoulli draw of parameter \(v_i\).
For \(a_i>n^{-5/8}\), the contribution is at least \(a_iL/10\) for large
\(n\), using \(D_{\rm bin}(a\Vert q)\ge a\ln(a/q)-a\) and
\eqref{eq:tilt}. Hence these \(a_i\)'s sum to at most \(60\).
The other \(a_i\)'s have squared sum at most \(n^{-1/4}\).
Together the bounds prove~\eqref{eq:fixed}.

\topic{Cost of repeated extraction}
Suppose the event in~\eqref{eq:rare} has \(\pi\)-probability exceeding
\(n^{-55/12+\zeta}\). Start with this event and \(I=\varnothing\), and
keep a subset at each step. Once~\eqref{eq:fixed} supplies an index,
retain \(v_i\ge c_*/2\), losing only a constant factor of mass. Among the
dyadic intervals for \(w_i\) retain one with maximal mass. There are
\(O(L)\) such intervals because \(w_i\ge d_{\rm m}\). Choose dyadic
intervals downwards from \(1\), so their upper endpoints
\(u_i=n^{-\beta_i}\) satisfy
\[
 u_i/2\le w_i\le u_i,\qquad
 0\le\beta_i\le \tfrac14-\frac{\ln L}{4L}.
\]
Add \(i\) to \(I\). The cost under the original product law of this
restriction on coordinate \(i\) is at most \(C n^{-3/4}u_i\).
For \(u_i\le1/2\) use the small-\(w_i\) bound in~\eqref{eq:tilt}.
For larger \(u_i\) use \(v_i\ge c_*/2\) and Markov's inequality.
Consequently the retained mass satisfies
\begin{equation}\label{eq:extracted}
 n^{-55/12+\zeta-o(1)}
 \le \pi(\text{retained event})
 \le C^{|I|}n^{-\sum_{i\in I}(3/4+\beta_i)}
\end{equation}
through any fixed number of steps. Each index is fixed by the current
conditional law. There is no union over possible choices of that index.

\topic{When extraction continues}
Suppose \(I=I_1\sqcup I_2\) with
\begin{equation}\label{eq:packing}
 \max\!\left(\sum_{i\in I_1}\beta_i,\sum_{i\in I_2}\beta_i\right)
 \le B_n:=\tfrac12-\frac{\ln L}{2L}.
\end{equation}
For a pattern \(u\) negative on \(I_1\) and positive on \(I_2\), both
\(D_I=u\) and \(D_I=-u\) have conditional probabilities at least
\(c_1 n^{-2B_n}=c_1L/n\) given each retained \(v\). Here \(|I|\le6\)
and \((1-v_i)/2\ge w_i^2/4\). Each probability dominates \(e_{\rm m}\).
Since \(|Tg(v)|\ge1-e_{\rm m}\), the conditional averages under both
patterns are within \(o(1)\) of the same sign, possibly depending on \(v\).
Hence
\[
 g'(x)=\tfrac12\big(g(u,x)+g(-u,x)\big)
\]
is odd on the remaining coordinates and \(|Tg'|\ge1-o(1)\).
At every invocation~\eqref{eq:extracted} leaves mass greater than
\(n^{-6}\), so~\eqref{eq:fixed} applies again.

Up to four indices always split into two sets of size at most two.
Thus we can extract five. If the three smallest of the five exponents
sum to more than \(B_n\), their mean is no larger than the mean of all
five and the total is at least \(5/6-o(1)\). The exponent in
\eqref{eq:extracted} is at least \(15/4+5/6-o(1)=55/12-o(1)\), a
contradiction. Otherwise split off the two largest and extract a sixth
index. If the six exponents sum to more than \(B_n\), the total cost
exponent is at least \(5-o(1)\). If they sum to at most \(B_n\), an empty
second group works, and seven basic costs already total \(21/4\).
Both alternatives contradict~\eqref{eq:extracted}.
\end{proof}

\subsection{One label shared by all rows}\label{sec:mart}
A joint label can induce strong correlations between rows. We use a
martingale to find many reliable one-row predictions, and only then
count labels. For \(j=0,\ldots,n\) put
\begin{equation}\label{eq:martingale}
 m_j=\E\!\left[\prod_{k>j}O_k\ \middle|\ Y,V_{\le j},X_{>j}\right],
 \qquad R_j=\left(\prod_{k\le j}O_k\right)m_j .
\end{equation}
Let \(\mathcal A_j\) be generated by \(X,Y,V_{\le j},O_{\le j}\).
Conditional on the revealed magnitudes, the signs and errors in those rows
provide no further information on the tail, since the kernel depends on
\(V\) alone. Thus \(R_j=\E[P\mid\mathcal A_j]\). The numbers
\(s_j=\E|R_j|=\E|m_j|\) are nondecreasing from \(\calS\) to \(1\).

Fix \(Y,V_{<j},X_{>j}\) and let \(g_j(X_j)=\sgn(m_{j-1})\), using
zero at ties. Reversing \(X_j\) can be effected by reversing the fair
orientation \(O_j\), so \(g_j\) is odd. A Bayes formula with zero on a
zero denominator gives such versions for every hypothetical label.
Conditional on \(Y,V_{\le j},X_{>j}\), the sign \(O_j\) is still fair and
\(D_j\) has the product error law for \(V_j\). Using
\(\E[R_j\sgn R_{j-1}]=s_{j-1}\) and oddness gives
\begin{equation}\label{eq:increment}
 s_j-s_{j-1}=\E\big[|m_j|-m_j Tg_j(V_j)\big]
 \ge \E\big[|m_j|(1-|Tg_j(V_j)|)\big].
\end{equation}

Suppose \(\calS\ge s>0\) along a subsequence. With probability at least
\(s/2\), all \(|m_j|\) stay at least \(s/2\). Indeed, stop the bounded
submartingale \(|R_j|\) at the first violation or at \(n\). Its expected
stopped value is at least \(s\) and at most \(s/2\) plus the probability
of no violation. By summing~\eqref{eq:increment}, the expected number of
rows with \(|m_j|\ge s/2\) but \(|Tg_j(V_j)|<1-e_{\rm m}\) is at most
\(2/(s e_{\rm m})=o(n)\). The expected number outside \(\mathcal B\) is
also \(o(n)\). For each fixed \(\omega>0\), with probability bounded away
from zero at least \((1-\omega)n\) rows therefore meet both conditions
in~\eqref{eq:rare}.

For the upper estimate, condition only on \(X=x\), and insert a
\emph{hypothetical} value \(y\) into the decision functions. Under this
conditional law the \(V_j\) are independent across rows. Reveal them in
order. Given the past, \(g_j\) is already fixed by \(y,V_{<j},x_{>j}\).
Lemma~\ref{lem:rare} now applies successively on any prescribed subset of
rows. The event for the actual randomized label is contained in the
union over the hypothetical labels. Its probability is at most
\begin{equation}\label{eq:union}
 M_n\,2^n n^{-(1-\omega)n(55/12-\zeta)}.
\end{equation}
Taking \(\omega,\zeta\) arbitrarily small proves the converse along every
subsequence with coherence bounded away from zero. Lemma~\ref{lem:capacity}
completes~\eqref{eq:magcost} and the separation~\eqref{eq:separation}.

\section{A converse with the entire physical system}\label{sec:full}
The magnitude argument used independent Pauli errors after averaging the
signs. A signed label can preserve interference. We now work directly
with the two columns of~\eqref{eq:psi}. The proof uses a row estimate
that allows an arbitrary matrix on the rest of the system. We state it
here, prove the block bound, and give the matrix proof in the appendices.

Write \(A\poly B\) for \(A\le C L^C B\), uniformly in all auxiliary
dimensions and message kernels. On one row let \(\calH_\pm\) be the
two parity spaces. Let
\[
 \phi(z)=\bigotimes_{i=1}^n
 \begin{pmatrix}\sqrt{(1+h_i)/2}\\ \sqrt{(1-h_i)/2}\end{pmatrix},
 \qquad
 \psi_\pm(z)=\sqrt2\,\Pi_\pm\phi(z),
\]
where \(\Pi_\pm\) are the spectral projections of \(Z^{\otimes n}\).
In the simultaneous Pauli \(X\) basis let \(J\) retain
\(|\sum_i x_i|\le3\sqrt n L\), with \(x_i=\pm1\) the eigenvalues.
It commutes with \(\Pi_\pm\) since \(Z^{\otimes n}\) reverses all \(x_i\).
Use the restriction of \(J\) to the appropriate sector on either side.
For a matrix \(W:\calH_+\otimes\mathcal K_+\to\calH_-\otimes\mathcal K_-\)
with arbitrary finite auxiliary spaces of equal dimension (smaller
spaces can be padded with zeros), set
\begin{equation}\label{eq:rowmap}
 \calT_z W=(\bra{J\psi_-}\otimes I)\,W\,(\ket{J\psi_+}\otimes I).
\end{equation}

\begin{lemma}[Uniform row estimate]\label{lem:row}
There is a measurable row set \(\calG\) with
\(\mu^n(\calG^c)=O(L^{-5/2})\) on which
\(\norm{(I-J)\psi_\pm}\le C e^{-c_0 L^2}\), for \(c_0>0\).
For \(p=n/L\), every \(W\) as above satisfies
\begin{equation}\label{eq:row}
 \int_{\calG}\norm{\calT_z W}_p^p\,\dd\mu^n(z)
 \poly \frac{n^{-7/4}}{d}\norm W_p^p ,
 \qquad \norm W_p^p=\Tr |W|^p .
\end{equation}
\end{lemma}

\topic{Proof structure}
The probability set in Appendix~\ref{sec:gram} controls the number of
sites of each size on one row. Near alignment by a common unitary
forces a small Gram difference for paired families of auxiliary columns.
The positive product kernel that remains after integrating a mixed term
gives an exponent \(3/2\). Appendix~\ref{sec:spectral} strengthens it to
\(7/4\) by separating the two spectral ranges of conditional averages.
A weighted similarity in the Walsh basis bounds the parity coefficient
of a nonlinear trace function even for noncommuting matrix inputs.
Appendix~\ref{sec:layers} passes from the paired-column estimate to all
singular values of an arbitrary \(W\). An estimate only for scalar
matrix elements would fail to account for the other rows.

\begin{proof}[Proof of the unrestricted converse assuming Lemma~\ref{lem:row}]
Use trace-norm duality to choose one unitary \(W_y\) between the two
whole-block sectors for each label. Positivity and normalization of the
kernel give
\begin{equation}\label{eq:blockmax}
 \calS\le \E\max_{y\le M_n}
 \big|\bra{\Psi_-} W_y\ket{\Psi_+}\big|.
\end{equation}
A single row contraction without \(J\) has operator norm as a map on
operators at most
\(\norm{\psi_+}\norm{\psi_-}=\sqrt{1-(\prod_i h_i)^2}\le1\).
Inserting \(J\) does not increase this bound. On every good row
\(z\in\calG\) insert \(J\) on both sides. Telescoping gives a uniform
error \(Cne^{-c_0L^2}\) before taking the maximum, with no factor \(M_n\).

Under the reference measure the number of bad rows is binomial. The
probability that more than \(n/L\) rows are bad is bounded by
\(\exp(-\Omega(n\ln L/L))\). Fix a set of bad rows and their positions.
Contract them first in \(W_y\). The resulting operator on the \(m\)
remaining rows is a contraction of order \(d^m\), with Schatten
\(p\)-power at most \(d^m\). Integrate the contractions on the good
rows in reverse order. At each application of~\eqref{eq:row} the other
rows form the auxiliary spaces. With
\(\alpha=C L^C n^{-7/4}\) the resulting integral is at most
\((\alpha/d)^m d^m=\alpha^m\). The good-row integrals are restricted
integrals without a conditional probability denominator.

Bound the maximum to the power \(p\) by the sum over labels, sum over
the row sets, and take a \(p\)-th root. We obtain
\begin{equation}\label{eq:blockfinal}
 \calS\le Cne^{-c_0L^2}+e^{-\Omega(n\ln L/L)}
 +\left[2^nM_n\,\alpha^{(1-1/L)n}\right]^{1/p}.
\end{equation}
Under~\eqref{eq:strong}, the logarithm of the bracket is at most
\(-(K-C)n\ln L+O(n)\). Taking \(K\) sufficiently large makes the last
term at most \(\exp(-\Omega(L\ln L))\). The entropy upper bound
in~\eqref{eq:capacity} proves~\eqref{eq:strong}, hence the necessary
bound in~\eqref{eq:fullcost}. The same proof applies on any indicated
subsequence.
\end{proof}

\section{Receivers that read most physical signs first}\label{sec:restricted}
We give a separate comparison for two classes of receiver. Both keep the
unrestricted position encoder. These restrictions apply to individual
blocks before any outer quantum code is decoded.

\begin{itemize}
\item In class \(\mathsf R\) the receiver first reads physical horizontal
\(Z\) signs irreversibly, leaving at most \(k_n=n^{o(1)}\) sites unread
in each row. The reading order and stopping decisions may use the label
and all previous readings, including readings from other rows.
Apart from the fixed identification of the completion vectors, no
coherent processing precedes or intervenes between the readings. The
receiver then has the remaining system, the label and the readings.
Arbitrary joint recovery is allowed.
\item Class \(\mathsf A\) additionally requires a single contraction for
each row to align its two remaining parity sectors. The contraction is
fixed by the label and the existing readings from the whole block.
The output retains the common logical bit coherently and may keep the
existing classical data and their functions. The operation preserves
the two logical populations. For each classical branch its cross
functional on product columns is a product of the row matrix elements
defined below, up to a branch phase. This definition includes separate
row isometries into common auxiliary spaces followed by discarding
those spaces. It excludes extra outcome flags from measuring the
retained states unless the same single-contraction representation is
proved.
\end{itemize}
Optimal coefficients for these classes refer to the capacity of the
resulting channels, optimized over the permitted preprocessing. Independent
local random choices can be fixed when bounding a mean cross norm.

\begin{theorem}[Costs after a preliminary readout]\label{thm:read}
A positive lower limit of capacity requires a coefficient of at least
\(11/4\) in \(\mathsf R\) and at least \(3\) in \(\mathsf A\).
If \(k_n\ge3\) eventually, the signed protocol belongs to both classes, so
\begin{equation}\label{eq:restricted}
 \tfrac{11}{4}\le C_{\pos}(\mathsf R)\le C_{\to1}(\mathsf R)\le3,\qquad
 C_{\pos}(\mathsf A)=C_{\to1}(\mathsf A)=3 .
\end{equation}
With at most two retained sites per row, capacity tends to zero even
with full knowledge of the positions.
\end{theorem}

\subsection{Completing the table of physical signs}
Under the reference measure draw the entire position array and,
conditional on it, independent signs \(s_i\) at all sites with probabilities
\((1+s_i h_i)/2\). The completed table is an integration device. Given the
table, the positions are independent with marginal densities at most
\(2\) relative to \(\mu\). Fix a hypothetical label and the table. Then
all adaptive paths, unread sets \(J\), and classical controls are fixed.

For a row with \(|J|\ge1\), write \(\psi^J_\pm\) for~\eqref{eq:psi} on the
retained sites, with dimension \(2^{|J|-1}\). The product of the read
signs may swap the sector order. Each read sign gives exactly its
sampling probability in the cross operator, and the probabilities on
unread signs sum to one. For fixed positions and read signs the
retained cross norm factors by rows, with row factor
\begin{equation}\label{eq:rowfactor}
 \Lambda_J=\sqrt{1-\left(\prod_{i\in J}h_i\right)^2}.
\end{equation}
Set \(\Lambda_\varnothing=0\). In class \(\mathsf A\) replace the factor by
\begin{equation}\label{eq:contractfactor}
 \Lambda_J(U)=\big|\bra{\psi_-^J}U\ket{\psi_+^J}\big|\le\Lambda_J ,
\end{equation}
taking the adjoint if needed for the sector order. The triangle
inequality bounds the total coherence after the prescribed processing
by the expectation of the product of these factors, averaged also over
the actual kernel. All readings in this calculation are readings of
the receiver's physical system. The encoder has no access to the table.
The two basis outputs are still orthogonal, so Lemma~\ref{lem:capacity}
applies.

Let
\begin{equation}\label{eq:readscale}
 d_0=n^{-1/4}L^{2/5},\qquad e_0=L^{6/5}/n,\qquad \delta=\sqrt{e_0}.
\end{equation}
A row is typical if all its \(|h_i|\ge d_0\). By~\eqref{eq:moments}
the failure probability is \(O(L^{-1/10})\). With probability tending to
one, all but \(o(n)\) rows are typical. If at most two sites remain, the
factor on a typical row is at most \(\exp(-d_0^4/2)\), for every possible
choice of sites. Thus even selection using the full positions gives an
upper bound \(o(1)+\exp(-n d_0^4/4)=o(1)\).

For clarity, this last bound controls the continuous flag as well. At
fixed \(n\) the conditional channel has a finite-dimensional matrix
density over the flag space, including the finite physical readings.
Take a finite dominating probability law such as the flag law for the
maximally mixed input. Conditional expectations on finite partitions
approximate the matrix density in \(L^1\), by simple-function
approximation. Simulating the detailed flag within each cell from the
dominating law gives this approximating channel from its finite
coarsening. In finite input dimension the error tends to zero in diamond
norm, by expanding in input matrix units. Every coarsening retaining
the readings and the choice of sites has the same upper bound on
coherence by the triangle inequality. For any fixed number of uses the
decoded states are limits of those for the simulated flags. Their
coherent information is bounded by the number of uses times the
uniform entropy upper bound in Lemma~\ref{lem:capacity}, by data
processing and the proof of that lemma. Continuity on the finite decoded
systems and the usual coherent-information converse give the same rate
bound for the detailed flag.

Next assume coherence is bounded below on a subsequence. With probability
bounded away from zero, all but \(o(n)\) rows are typical and have factor
at least \(1-e_0\). Indeed, more than \(n/\sqrt{ne_0}\) factor violations
would bound the product by \(\exp(-\sqrt{ne_0})=o(1)\). We estimate this
event conditional on a fixed completed table, testing one hypothetical
label at a time.

\subsection{Three significant sites are necessary}
Call a retained site significant if \(v_i\ge n^{-\zeta}\), where
\(0<\zeta<1/16\) is fixed. Four or more occur in a given row with
probability at most \(n^{-3+4\zeta+o(1)}\), since each marginal has
mean at most \(2c\) and there are at most \(n^{o(1)}\) sites. The product
of \(|h_i|\) over all nonsignificant retained sites is \(1-o(1)\).
With at most two significant sites, typicality forces
\(\left|\prod_J h_i\right|\ge(1-o(1))d_0^2\gg\delta\), ruling out the
required factor.

With exactly three significant sites, their absolute product is at most
\(C\delta\), and each has \(|h_i|\le C\delta/d_0^2=o(1)\).
For a fixed triple the density in the three \(h_i\)'s is at most
\(C(c/r)^3\) near zero. The volume in \([0,1]^3\) where the product is at
most \(x\in(0,1]\) is \(x(1+|\ln x|+|\ln x|^2/2)\), by integration.
Summing over triples gives the one-row probability bound
\(n^{-11/4+o(1)}\) for class \(\mathsf R\), including the four-site
exception.

\subsection{Eliminating the other retained sites for a single contraction}
Fix the index set \(I\) of the three significant sites and the positions at all other retained sites.
These other sites are nonsignificant, so their unit product state has parity expectation \(h_0\) with
\(|h_0|=\prod_{i\in J\setminus I}|h_i|=1-o(1)\ge1/2\) for large \(n\). We show that on at least
half the conditional mass of successful typical triples, one real
orthogonal matrix on the triple achieves real overlap \(1-O(e_0)\).
Zero mass requires no argument.

First a common phase suffices. On the successful set both full column
norms squared are \(1+O(\delta)\) and the product of the norms is at most
one. For unit input and target columns \(x,y\), the contraction \(U\)
satisfies \(\norm{Ux-e^{i\theta}y}=O(\delta)\) for some phase, with
\(1-\norm{Ux}^2=O(e_0)\). For any two points,
\[
 |\ip{x}{x'}-\ip{Ux}{Ux'}|\le
 \sqrt{(1-\norm{Ux}^2)(1-\norm{Ux'}^2)}=O(e_0).
\]
As the three \(|h_i|\) tend uniformly to zero, both the input and
target inner products across points are real and
converge to one. The imaginary part of the relative phase is therefore
\(O(\delta)\) and its real part is positive. Aligning with one reference
phase leaves real overlap \(1-O(e_0)\) at every successful point, also
for the original unnormalized columns.

Now normalize the restricted measure of successful triples to one.
Let \(G_\pm\) be the Gram operators of the three-site columns for this
measure. They have total trace two and finite joint support. Appending
the fixed product state gives
\begin{equation}\label{eq:grammix}
 G_{\pm,h_0}=\tfrac12\big[(1\pm h_0)G_++(1\mp h_0)G_-\big].
\end{equation}
This follows by expanding the parity projections. Moreover,
\begin{equation}\label{eq:mixloss}
 1-\fid(G_{+,h_0},G_{-,h_0})
 \ge \tfrac12 h_0^2\big[1-\fid(G_+,G_-)\big].
\end{equation}
For any common measurement denote the original outcome masses by
\(a_j,b_j\) and put \(x_j=(a_j-b_j)/(a_j+b_j)\), dropping zero masses.
The classical fidelity loss is the mean of \(1-\sqrt{1-x_j^2}\) with
weights \((a_j+b_j)/2\). Mixing replaces \(x_j\) by \(h_0x_j\). Use
\(x^2/2\le1-\sqrt{1-x^2}\le x^2\) and take the supremum over
measurements, by the characterization in Lemma~\ref{lem:capacity}.

The common phase and the partial cross-operator identity bound the
left-hand side of~\eqref{eq:mixloss} by \(O(e_0)\). Hence the optimal
average real loss on the triple alone is \(O(e_0)\). The columns are
real, so a real singular value decomposition gives one orthogonal
matrix attaining this optimum. The pointwise loss is nonnegative.
Markov's inequality proves the half-mass assertion.

\subsection{Volume for a single contraction}\label{sec:volume}
In the three-site basis~\eqref{eq:column} the resulting \(V\in O(4)\)
satisfies, on the half-mass subset,
\begin{equation}\label{eq:volume}
 \norm{(I-V)A+(I+V)B}\le C\delta .
\end{equation}
Indeed use \(\norm{p_+}^2+\norm{p_-}^2=2\) and interchange \(V,V^\top\)
if necessary. Here \(d_0/2\le |t_i|=o(1)\) and
\(|t_1t_2t_3|\le C\delta\). We bound the volume uniformly in \(V\).

If \(\opn{I-V}\ge1\), existence of a successful point forces the first
column of \(I-V\) to have norm \(o(1)\). Some entry of its last three
columns therefore has magnitude bounded below. The corresponding
component of the left-hand vector in~\eqref{eq:volume} has a partial
derivative bounded away from zero in the associated variable \(t_i\),
since every derivative of \(B\) is \(o(1)\) in this box. With the other
two variables fixed, the available length is \(O(\delta)\). The other
two have product at most \(C\delta/d_0\) in absolute value. This gives
volume \(O(L\delta^2/d_0)\).

If \(\opn{I-V}<1\), the matrix \(K=(I+V)^{-1}(I-V)\) is bounded and real
skew-symmetric, and \(\norm{B+KA}\le C\delta\). Its zero diagonal is
decisive. For each pair of distinct indices \(j,k\), the component
containing \(t_jt_k\) has no dependence on the third variable. It gives
\[
 |t_jt_k+\alpha t_j+\beta t_k+\gamma|\le C\delta
\]
for fixed coefficients. At fixed \(t_j\) the length for \(t_k\) is at
most \(\min(2,C\delta/|t_j+\beta|)\). Each coordinate projection thus
has area \(O(\delta L)\). By the three-dimensional Loomis--Whitney
inequality, the square of the volume is at most the product of the
three areas. Equivalently, bound the set's indicator by the three
projection indicators multiplied together and use Cauchy--Schwarz
twice. The volume is \(O((\delta L)^{3/2})\).

Both bounds are \(n^{-3/4+o(1)}\). The density near zero in the three
\(t_i\)'s is \(O((c/r)^3)\). The half-mass loss costs only a factor of two.
Summing over candidate triples and including the four-site exception
bounds the one-row probability in class \(\mathsf A\) by
\(n^{-3+4\zeta+o(1)}\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:read}]
Given the completed table and a hypothetical label, every row test
involves only its own positions. The conditional law factors across rows,
even if the readout path used outcomes from several rows. A union over
subsets of rows and labels bounds the probability of at least
\((1-\omega)n\) typical successful rows by
\[
 M_n\,2^n n^{-(1-\omega)n(\gamma-o(1))},
 \qquad
 \gamma=\begin{cases}11/4&\text{in }\mathsf R,\\
                      3-4\zeta&\text{in }\mathsf A .
         \end{cases}
\]
The actual randomized label is covered. Let \(\omega,\zeta\) tend to
zero after the large-\(n\) limit. Section~\ref{sec:signed} supplies
the matching upper bound in \(\mathsf A\) when three sites may remain.
\end{proof}

\subsection{Two limits of the single-contraction argument}\label{sec:examples}
\begin{example}[Additional classical outcomes]\label{ex:flags}
Consider two retained sites with \(h_1=h_2=\pm a\), \(0<a<1\).
The normalized positive-sector vectors are
\(u_\pm=(1\pm a,1\mp a)^\top/\sqrt{2(1+a^2)}\).
The negative-sector vector is always \(v=(1,1)^\top/\sqrt2\).
In both sectors measure the auxiliary coordinate in the basis
\(e_\pm=(1,\pm i)^\top/\sqrt2\), preserving the logical label.
For either input, \(\sum_k|\ip{e_k}{u_\pm}\ip{v}{e_k}|=1\), since all
real unit vectors give both outcomes with probability \(1/2\).
If one contraction \(U\) attained \(|\ip v{Uu_\pm}|=1\) for both
points, \(U^\dagger v\) would be parallel to two noncollinear vectors.
Thus a pointwise sum of branch moduli need not admit the representation
in~\eqref{eq:contractfactor}. Averaging the two inputs equally before
taking branch moduli gives only \(1/\sqrt{1+a^2}\), about \(0.857493\)
at \(a=0.6\).
\end{example}

\begin{example}[An auxiliary direction depending on the record]\label{ex:swap}
Identify the two triple sectors using~\eqref{eq:column}. Let
\(\mathrm{SWAP}\) exchange this four-dimensional coordinate with an
auxiliary space of the same dimension. Then
\[
 (\bra{p_-}\otimes I)\,\mathrm{SWAP}\,(\ket{p_+}\otimes I)
   =\ket{p_+}\!\bra{p_-}.
\]
Its norm always equals \(\sqrt{1-(h_1h_2h_3)^2}\).
For \(|t_i|\asymp n^{-1/6}/L\) the norm loss is \(o(1/n)\) on a box
of volume \(\asymp n^{-1/2}L^{-3}\), larger than the scalar volume
bound in Section~\ref{sec:volume}. The maximizing right singular
direction depends on the true positions. A receiver would have to
obtain that direction from the resources of the channel. The example
invalidates the pointwise operator-norm extension of the volume bound.
Neither example provides a lower-cost protocol.
\end{example}

\section{Discussion}\label{sec:discussion}
For a fixed position instrument the encoder's access to relative signs
changes the leading communication cost. Three reported locations per row,
with \(O(\log_2\ln n)\) extra bits per location, suffice for capacity
tending to one. An encoder restricted to magnitudes needs a larger
coefficient even under the positive-capacity criterion. The signs
themselves cost only \(O(n)\) bits in our construction. They allow us
to reduce the number of locations reported per row. The physical
difference is the interference between complementary error amplitudes.
It is visible in the pair products in~\eqref{eq:halfdiff} and disappears
in the conditional Pauli channel in Section~\ref{sec:hidden}.

These conclusions concern one encoded logical qubit and one measured
edge direction at \(r^2=\tfrac32\ln n\). The row decomposition exploits
the cycle constraint of this code. It gives no general threshold for
topological order. The unrestricted coefficients remain in
\([7/4,3]\), and their equality is unresolved. The readout restrictions
in Theorem~\ref{thm:read} are substantive because the other physical
sites can participate coherently in an unrestricted recovery.

\pdfbookmark[2]{Reproducibility and use of AI}{disclosure}
\subsection*{Reproducibility and use of AI}
One finite check uses \(n=3\) and conditions all nine values of \(|t|\) to lie in
\([0.18,0.24)\). Retain all three sites in each row and use the trial
step \(\Delta=0.06\). Gaussian quadrature in~\eqref{eq:t-density} and a
sum over all \(512\) sign patterns give a conditional coherence of
\(0.992774\) for~\eqref{eq:rotation}. With full magnitudes the corresponding
optimum is \(0.968666\). Indeed, the error odds are \(t_i^2\) and
\(0.24^4<0.18^2\), so majority decoding is optimal throughout this event.
This conditional comparison illustrates the action of the rotation.
The communication bounds are unconditional and follow from the proofs.

Internal computational checks covered the physical reduction, the
quantizer, joint randomized labels, the matrix calculations and both
examples in Section~\ref{sec:examples}. The verification software is
not included. No quantum hardware experiment was performed.

OpenAI's ChatGPT and Codex generated most of the text and contributed
substantially to the mathematical development, proof checks,
literature checks and verification software. AI-assisted internal
reviews informed the error analysis and the scope of the receiver
restrictions. Rui Hao has checked and understood the overview and
the statements of the main results. The author has not verified all
the proofs. This work has not undergone external peer review and
makes no claim to an exhaustive assessment of priority.

\appendix

\clearpage
\section{Paired columns, Gram matrices and a positive kernel}\label{sec:gram}
All integrals in the appendices use the product reference measure of
one row unless indicated otherwise. A primed variable denotes an
independent copy. For \(S\subseteq[n]\) write \(h_S=\prod_{i\in S}h_i\)
and similarly for \(v_S\), with empty products equal to one.
All bounds denoted by \(\poly\) allow fixed powers of \(L\), never powers
of the auxiliary dimension.

\subsection{A set of typical rows}\label{sec:typical}
Put \(\rho=n^{-1/4}L^{-2}\). Exclude \(|h|<\rho\) and split the
remaining positions into \(O(L)\) classes, separating the sign of \(h\).
For \(\rho\le|h|\le1/2\), use dyadic intervals for \(|h|\) starting at
\(\rho\). On each interval take its lower endpoint \(l_\alpha\) and set
\(u_\alpha=1\). For \(|h|>1/2\), use dyadic intervals of \(v\) above \(c\)
and one last class \(v\le c\). Take \(l_\alpha=1/2\) and the upper endpoint
\(u_\alpha\) of the \(v\) interval. Truncate intervals at the indicated
boundaries, using \(u_\alpha=c\) in the last class. In class \(\alpha\)
we have \(|h|\ge l_\alpha\), \(v\le u_\alpha\le1\). Write \(p_\alpha\)
for its probability and put
\begin{equation}\label{eq:envelope}
 p_\alpha^*=\min\{1,Cc\, l_\alpha/u_\alpha\},\quad
 N_\alpha=C(np_\alpha+L^2),\quad b_\alpha=u_\alpha/l_\alpha .
\end{equation}
By~\eqref{eq:moments}, a sufficiently large constant gives
\(p_\alpha\le p_\alpha^*\), including the last class. In particular,
\(p_\alpha^*\ge c_1 n^{-1}L^{-2}\) and \(b_\alpha\le\rho^{-1}\).

Let \(\calG\) consist of rows on which every site belongs to a class, each
class has at most \(N_\alpha\) sites, and \(\sum_i v_i\le\sqrt n L\).
The excluded small-\(|h|\) region has row probability \(O(nc\rho/r)
=O(L^{-5/2})\). Binomial tails bound the excessive class counts by
\(O(L e^{-c_1L^2})\), and the last condition fails with probability at
most \(nc/(\sqrt n L)\). This proves the required probability bound.
Repeated conditioning will use the two bounds
\begin{equation}\label{eq:counts}
 B_2:=\sum_\alpha b_\alpha^2p_\alpha^*N_\alpha\poly n^{-1/2},
 \qquad B_1:=\sum_\alpha b_\alpha N_\alpha\poly n^{1/4}.
\end{equation}
Indeed the terms for \(B_2\) are \(O(nc^2+L^2c/\rho)\) per class,
and those for \(B_1\) are \(O(nc+L^2/\rho)\).

\subsection{A common unitary and record-dependent columns}
For each \(z\), let \(A_z,B_z\) be isometries of the same column count
\(k_z\) into the two auxiliary spaces, respectively. Take the families to
be measurable. The rank \(k_z\) may vary, is allowed to vanish, and is
zero off \(\calG\). Define
\begin{equation}\label{eq:paired}
 \begin{gathered}
 P_z=A_zA_z^\dagger,\qquad Q_z=B_zB_z^\dagger,\qquad
 R_z=B_z A_z^\dagger,\qquad q=\E k_z,\\
 a_z=\psi_+(z)\otimes A_z,\qquad b_z=\psi_-(z)\otimes B_z .
 \end{gathered}
\end{equation}
Assume there is a unitary \(U\) independent of \(z\), between the two
row sectors tensored with their auxiliary spaces, such that
\begin{equation}\label{eq:alignment}
 \Frob{Ua_z-b_z}^2\le\epsilon k_z,\qquad \epsilon\poly n^{-1}.
\end{equation}
The constants below may depend on the fixed polylogarithmic bound on
\(\epsilon\). They are uniform over all choices of the paired columns.

\begin{proposition}[Two estimates for aligned columns]\label{prop:split}
Under~\eqref{eq:alignment}, \(Z_0=\E b_za_z^\dagger\) satisfies
\begin{equation}\label{eq:baseline}
 d\Frob{Z_0}^2\poly n^{-3/2}q .
\end{equation}
There also exists a decomposition
\begin{equation}\label{eq:split}
 Z_0=G_0+H_0,\qquad d\Frob{G_0}^2\poly n^{-7/4}q,\qquad
 \trn{H_0}\poly n^{-1/8}q .
\end{equation}
\end{proposition}
This appendix proves~\eqref{eq:baseline} and the conditional estimates
needed for~\eqref{eq:split}. Appendix~\ref{sec:spectral} proves the split.
The distinct projections \(P_z,Q_z\) are essential for the singular
vectors used in Appendix~\ref{sec:layers}.

\subsection{Gram differences at the covariance scale}\label{sec:band}
Fix a set \(T\) of at most three sites and specify one class for each.
Call the resulting cylinder \(E\), and put
\[
 \pi_E=\prod_{i\in T}p_{\alpha(i)},\qquad
 \pi_E^*=\prod_{i\in T}p_{\alpha(i)}^*,\qquad
 q_E=\E\one_E k_z,\qquad l_T=\prod_{i\in T}l_{\alpha(i)} .
\]
For the empty cylinder \(E=\Omega\) no sites are specified. We claim
\begin{equation}\label{eq:gram}
 d\iint_{E\times E}
 \Frob{a_z^\dagger a_{z'}-b_z^\dagger b_{z'}}^2
 \dd\mu^n(z)\dd\mu^n(z')
 \le C\pi_E\big(\epsilon+e^{-c_1 L^2}\big)q_E .
\end{equation}

Recall the band \(J\) in~\eqref{eq:rowmap}. Measuring the Pauli \(X\)'s
on \(\phi(z)\) gives independent signs with means \(v_i\). On \(\calG\),
Hoeffding's inequality gives
\(\norm{(I-J)\phi(z)}^2\le C e^{-c_1L^2}\), and the bound also holds
for \(\psi_\pm\) since \(J\) commutes with parity. This proves the tail
part of Lemma~\ref{lem:row}. For the Gram bound, a bare tail estimate
would lose the factor \(1/d\). To preserve it we also need a covariance
estimate. Since a conditional one-site density matrix has trace one,
\begin{equation}\label{eq:covariance}
 \E\one_E\ket{\phi}\!\bra{\phi}
 \preceq C\pi_E\,2^{-n}
 \left(I_T\otimes\bigotimes_{i\notin T}(I+cX_i)\right),
\end{equation}
where \(X_i\) is the Pauli matrix at \(i\). The constant absorbs
\(2^{|T|}\). On \(J\) the right side has norm \(O(\pi_E/d)\), since
\(c(3\sqrt n L+3)=o(1)\). On a band \(J_m\) given by
\(m\sqrt n<|\sum x_i|\le(m+1)\sqrt n\), \(m=3L,3L+1,\ldots\),
it has norm at most \(C(\pi_E/d)\exp(c\sqrt n(m+1))\).
Each of the columns \(\psi_\pm(z)\) for \(z\in\calG\) has squared mass
at most \(C\exp(-c_1m^2)\) on that band.

View \(\one_E a_z,\one_E b_z\) as column kernels of Hilbert--Schmidt
operators \(\mathsf X,\mathsf Y\), with column index \((z,j)\),
\(1\le j\le k_z\), and measure \(\mu^n\) times counting measure.
One can pad the columns by zeros to a fixed finite multiplicity.
The projections \(P_z,Q_z\preceq I\) and~\eqref{eq:covariance} imply
\[
 \opn{J\mathsf X}^2,\ \opn{J\mathsf Y}^2\le C\pi_E/d,\qquad
 \E\ket{J\psi_\pm}\!\bra{J\psi_\pm}\preceq C I/d.
\]
For a discarded band,
\[
 \Frob{\mathsf X^\dagger J_m\mathsf X}
 \le \opn{J_m\mathsf X}\Frob{J_m\mathsf X}
 \le C(\pi_Eq_E/d)^{1/2}
 e^{c\sqrt n(m+1)/2-c_1m^2/2}.
\]
Their sum is at most \(C(\pi_Eq_E/d)^{1/2}e^{-c_2L^2}\), and likewise
for \(\mathsf Y\). For the central band,
\(\Frob{UJ\mathsf X-J\mathsf Y}^2\le
 C(\epsilon+e^{-c_2 L^2})q_E\) by~\eqref{eq:alignment} and the two
column tails. Subtract the two central Gram matrices, pair each
difference with one operator norm, and add the discarded terms.
Squaring proves~\eqref{eq:gram}. No commutation of \(U\) and \(J\)
is required.

\subsection{A nonnegative product kernel}\label{sec:positive}
Set \(K=\ip{\phi(z)}{\phi(z')}\) and
\(H=\ip{\phi(z)}{Z^{\otimes n}\phi(z')}\). The two sector inner products
are \(K\pm H\), and direct one-site multiplication gives
\begin{equation}\label{eq:kernels}
 \begin{aligned}
 2^n K^2&=\prod_i(1+h_i h_i'+v_i v_i'),&
 2^n H^2&=\prod_i(1+h_i h_i'-v_i v_i'),\\
 2^n K H&=\prod_i(h_i+h_i').
 \end{aligned}
\end{equation}
For \(C=A_z^\dagger A_{z'}\) and \(D=B_z^\dagger B_{z'}\) the integrand
in~\eqref{eq:gram} is
\begin{equation}\label{eq:mixed}
 K^2\Frob{C-D}^2+H^2\Frob{C+D}^2
 +2KH\big(\Tr P_zP_{z'}-\Tr Q_z Q_{z'}\big).
\end{equation}
The last term need not vanish. The one-site integral kernel \(h+h'\)
on \(L^2(\mu)\) interchanges \(1\) and \(h/\sqrt{1-\eta}\) with
multiplier \(\sqrt{1-\eta}\), and annihilates their orthogonal
complement. Its \(n\)-fold product has norm at most \(e^{-n\eta/2}\).
Apply this bound entry by entry to \(\one_E P_z,\one_E Q_z\), using
\(\E\one_E\Frob{P_z}^2=\E\one_E\Frob{Q_z}^2=q_E\).
After integration and multiplication by \(d\), the mixed term costs
at most \(2e^{-n\eta/2}q_E\).

Since \(K^2\ge H^2\), the first two terms are at least
\(2H^2(\Tr P_zP_{z'}+\Tr Q_zQ_{z'})\).
For \(z,z'\in E\), each specified factor
\(1+h_i h_i'-v_i v_i'\ge2l_{\alpha(i)}^2\) because the signs agree.
All the other factors are nonnegative by the unit-circle identity
\(h_i^2+v_i^2=1\). The trace of a product of positive matrices is
nonnegative. Consequently, for \(D_z=P_z\) or \(Q_z\),
\begin{equation}\label{eq:positive}
 \begin{aligned}
 \mathcal K_T(D,E)
 &:=\iint_{E^2}\prod_{i\notin T}(1+h_i h_i'-v_i v_i')\,
           \Tr D_zD_{z'}\dd\mu^n(z)\dd\mu^n(z')\\
 &\poly n^{-1}l_T^{-2}\pi_E^*q_E .
 \end{aligned}
\end{equation}
The envelope \(\pi_E^*\) is bounded below by a fixed inverse power
up to logarithms. It absorbs both superpolynomial errors without
division by a small true class probability.

\subsection{Walsh sums and conditioning on several coordinates}
For a matrix field \(D_z\) write
\begin{equation}\label{eq:D}
 \mathcal D_T^k(D,E)=
 \sum_{\substack{S\subseteq T^c\\|S|=k}}
 \ \sum_{F\subseteq(T\cup S)^c}
 \Frob{\E\one_E v_S h_F D_z}^2,\qquad k\ge0 .
\end{equation}
Expanding the product in~\eqref{eq:positive} gives
\(\mathcal K_T=\sum_{k\ge0}(-1)^k\mathcal D_T^k\) for \(P,Q\), so
\begin{equation}\label{eq:alternating}
 \mathcal D_T^0\le \mathcal K_T+
          \sum_{k\ {\rm odd}}\mathcal D_T^k.
\end{equation}

\begin{lemma}[Higher differences]\label{lem:higher}
If \(\Frob{D_z}^2\le k_z\), then for any fixed positive integer \(m\),
\begin{equation}\label{eq:higher}
 \sum_{k\ge m}\mathcal D_T^k(D,E)\le C_m n^{-m/2}\pi_E q_E .
\end{equation}
\end{lemma}
\begin{proof}
First integrate the \(T\) coordinates with the restriction \(E\).
Cauchy--Schwarz gives squared \(L^2\) norm at most \(\pi_E q_E\) for
the remaining field. Estimate the analysis operator in~\eqref{eq:D}
by its adjoint, the synthesis
\(\sum_{S,F}v_Sh_F C_{S,F}\) for \(|S|\ge m\).
Expand \(v_i=c+(v_i-c)\). For \(u\) centered factors and \(j\) constants,
a fixed centered set and \(F\) collect at most \(\binom nj\) coefficients,
and each coefficient is used \(\binom{u+j}u\) times. For fixed \(u,j\)
distinct centered sets and \(F\)'s are orthogonal, since \(1,h,v-c\)
are pairwise orthogonal. The norm of this layer is at most
\[
 \eta^{u/2}c^j
 \sqrt{\binom nj\binom{u+j}{u}}\,
 \left(\sum_{S,F}\Frob{C_{S,F}}^2\right)^{1/2}.
\]
Here \(\sqrt\eta\le n^{-3/8}\) and \(\sqrt n\,c=n^{-1/4}\).
Bounding the second binomial by \(2^{u+j}\) gives a geometric tail
of order \(O_m(n^{-m/4})\) after summing over \(u+j\ge m\). Squaring
proves~\eqref{eq:higher}.
\end{proof}

For \(i\notin T\) set \(E_{i\alpha}=E\cap\{z_i\text{ in class }\alpha\}\).
For \(D=P,Q\),
\begin{equation}\label{eq:descend}
 \mathcal D_T^1(D,E)
 \le CL\sum_{i\notin T,\alpha} u_\alpha^2
       \mathcal D_{T\cup\{i\}}^0(D,E_{i\alpha}).
\end{equation}
To see this, split by the class at \(i\) and apply Cauchy--Schwarz over
the \(O(L)\) classes. Now sum over \(F\) to produce the nonnegative
kernel \(\prod_{j\notin T\cup\{i\}}(1+h_jh_j')\).
Only at this stage use \(v_iv_i'\le u_\alpha^2\), since
\(\Tr D_zD_{z'}\ge0\). For \(D=R\) from~\eqref{eq:paired}, the same
bound holds with the average of the two right sides for \(P,Q\).
Indeed,
\begin{equation}\label{eq:polarized}
 |\Tr R_z^\dagger R_{z'}|\le
 \tfrac12\big(\Tr P_zP_{z'}+\Tr Q_zQ_{z'}\big)
\end{equation}
by Frobenius Cauchy--Schwarz. These estimates also allow a scalar multiplier of modulus
at most one in the left-hand integral, provided it is independent of the summation index \(F\).
Take absolute values after summing over \(F\).

For each class, \(\sum_{i\notin T}q_{E_{i\alpha}}\le N_\alpha q_E\),
by the count condition on \(\calG\). Applying~\eqref{eq:positive},
\eqref{eq:alternating}, and~\eqref{eq:higher} at \(|T|=3\), then
using~\eqref{eq:descend} downward, yields for \(D=P,Q\)
\begin{equation}\label{eq:conditional}
 \mathcal D_T^0(D,E)\poly \pi_E^* q_E
 \begin{cases}
 n^{-1}l_T^{-2}+n^{-1/2}, & |T|=3,\\
 n^{-1}l_T^{-2}, & |T|=1,2 .
 \end{cases}
\end{equation}
In detail, at two sites the singleton term is bounded, after removal
of \(\pi_E^*q_E\), by a logarithmic factor times
\(B_2(n^{-1}l_T^{-2}+n^{-1/2})\).
Equation~\eqref{eq:counts} makes this \(O(n^{-1}l_T^{-2})\) up to
logarithms. The higher odd terms cost \(O(n^{-3/2})\) by
Lemma~\ref{lem:higher}. Repeat at one site with the two-site bound.
If \(q_E=0\) all terms vanish.

\subsection{Off-diagonal blocks and the baseline estimate}\label{sec:residual}
Define \(C_E=d\,\E\one_E b_z a_z^\dagger\). Label its blocks by an
input positive string \(s\) and an output negative string \(s'\).
Their difference set \(S=\{i:s_i\ne s_i'\}\) has odd cardinality.
The block is
\(\E\one_E v_S\prod_{i\notin S}(1+s_i h_i)R_z\).
For any fixed such \(S\), all characters of \(s\) avoiding \(S\) are
orthogonal on the positive sector. Indeed \(S\ne\varnothing\)
prevents two such characters from being complements. Consequently
\begin{equation}\label{eq:walsh}
 d^{-1}\Frob{C_E}^2=\sum_{k\ {\rm odd}}\mathcal D_\varnothing^k(R,E).
\end{equation}
In this formula the restriction \(\one_E\) is simply part of the field
in~\eqref{eq:D}, with all sites included in the character sum.
For \(E=\Omega\) the \(k\ge3\) terms cost \(O(n^{-3/2}q)\) by
Lemma~\ref{lem:higher}. For \(k=1\), use the polarized form of
\eqref{eq:descend}, the one-site estimate~\eqref{eq:conditional},
and~\eqref{eq:counts}. The bound is \(n^{-1}B_2q\) up to logarithms.
Since \(C_\Omega=dZ_0\), this proves~\eqref{eq:baseline}.

We need two more precise estimates. Subscripts on \(C_E\) below indicate
that only the designated difference sets are kept. First,
\begin{equation}\label{eq:multi}
 d^{-1}\Frob{(C_\Omega)_{|S|\ge3}}^2\poly n^{-2}q .
\end{equation}
For at least five differences use~\eqref{eq:higher} with \(m=5\).
For exactly three, split all three sites into classes. Cauchy--Schwarz
costs \(O(L^3)\) for this split. As in~\eqref{eq:descend}, summing the
remaining characters first gives the positive kernel. The resulting
bound is a sum of the three-site terms of~\eqref{eq:conditional} for
\(P,Q\), weighted by \(\prod_{i\in S}u_{\alpha(i)}^2\).
Counting the sites in sequence costs at most \(B_2^3\) for each term
after including the factors \(l_T^{-2}\), which are at least one.
This yields \((n^{-1}+n^{-1/2})B_2^3q\) up to logarithms, as claimed.

Second, specify one site \(i\) and one signed class \(\alpha\).
For the rest of Appendix~\ref{sec:gram} set
\(E=\{z_i\text{ in class }\alpha\}\), \(p_0=p_\alpha^*\),
\(l=l_\alpha\) and \(u=u_\alpha\). Then
\begin{equation}\label{eq:r}
 r_E:=d^{-1}\Frob{(C_E)_{S\ne\{i\}}}^2
 \poly p_0 q_E\,n^{-3/2}l^{-2}.
\end{equation}
The four contributions are listed in Table~\ref{tab:r}. A possible
\(h_i\) or \(v_i\) is included in the integrand before integrating over
\(i\). It need not be independent of the auxiliary columns.
\begin{table}[htbp]
\centering\small
\caption{Terms in~\eqref{eq:r} after factoring out \(p_0q_E\) and
fixed powers of \(L\).}\label{tab:r}
\begin{tabular}{@{}p{.215\linewidth}p{.254\linewidth}p{.457\linewidth}@{}}
\toprule
Difference set & Upper bound & Estimate on the remaining sites\\
\midrule
\(S=\{j\},\ j\ne i\) &
 \(n^{-1}l^{-2}B_2\) &
 Split \(F\) by membership of \(i\), then condition on the class at
 \(j\) and use the two-site bound.\\[3pt]
\(i\notin S,\ |S|\ge3\) &
 \(n^{-3/2}\) &
 Include \(1\) or \(h_i\) in the restricted field and use
 \eqref{eq:higher} with \(m=3\).\\[3pt]
\(i\in S,\ |S|=3\) &
 \((n^{-1}l^{-2}+n^{-1/2})B_2^2\) &
 Split two more classes, use the three-site bound, and count both
 sites by~\eqref{eq:counts}.\\[3pt]
\(i\in S,\ |S|\ge5\) &
 \(n^{-2}\) &
 Include \(v_i\) in the restricted field and use~\eqref{eq:higher}
 with \(m=4\).\\
\bottomrule
\end{tabular}
\end{table}
In the first and third rows one uses~\eqref{eq:polarized} after summing
the remaining characters, exactly as for~\eqref{eq:multi}. All four
bounds imply~\eqref{eq:r} since \(B_2\poly n^{-1/2}\).

\section{A spectral refinement of the paired-column bound}\label{sec:spectral}
The single-site terms in~\eqref{eq:walsh} require greater precision.
We compare the heavier of two sector blocks with the corresponding
cross block. The function used in the comparison is quadratic at
small singular values and nearly linear at large ones. Its parity
coefficient is controlled by the next lemma.

\subsection{A nonlinear parity estimate}\label{sec:parity}
Set \(\tau=n^{-1/4}L^4\). For \(x\ge0\) and \(\lambda>0\) write
\begin{equation}\label{eq:f}
 f_\lambda(x)=\frac{x^2}{1+x/\lambda},\qquad
 \calF_\lambda(D)=\Tr f_\lambda(|D|),\qquad |D|=\sqrt{D^\dagger D}.
\end{equation}
\begin{lemma}[Parity of a matrix trace function]\label{lem:parity}
Let \(s\) be \(N=n-1\) independent fair signs and let
\(\sigma(s)=\prod_j s_j\). Suppose
\begin{equation}\label{eq:posterior}
 D_s=\int\prod_{j=1}^N(1+s_jh_j)R(z)\dd\mu^N(z),\qquad
 0\preceq R(z)\preceq p_0 I,\qquad
 \int\Frob{R(z)}^2\dd\mu^N(z)\le M.
\end{equation}
For \(\lambda=p_0\tau>0\), uniformly in the matrix size, for sufficiently
large \(n\) we have
\begin{equation}\label{eq:parity}
 \left|\E_s\sigma(s)\calF_\lambda(D_s)\right|\le n^{-20}M .
\end{equation}
\end{lemma}
\begin{proof}
Let \(\mathcal D\) denote multiplication by \(D_s\) on the vector-valued
\(L^2\) space of fair signs. In the normalized Walsh basis indexed by
subsets, the \(F,G\) block is
\(\widehat D_{F\triangle G}=\int h_{F\triangle G}R\dd\mu^N\).
Set \(t=40L/n\) and \(W_{FF}=e^{t|F|}I\), with other blocks zero.
For \(\mathcal D_t=W\mathcal D W^{-1}\) define
\[
 K_t(h)=
 \begin{pmatrix}1&e^{-t}h\\ e^t h&1\end{pmatrix}.
\]
Taking Walsh matrix elements and using \(\E K_t=I\) gives
\begin{equation}\label{eq:noncomm}
 I-2\mathcal D_t/p_0
 =\int\left(\bigotimes_{j=1}^N K_t(h_j)\right)
         \otimes(I-2R(z)/p_0)\dd\mu^N(z).
\end{equation}

\topic{Balanced one-site factors}
Put \(\xi=\E(1-|h|)\), so \(\eta/2\le\xi\le\eta\).
Let \(H=\diag(-1,1)\), \(L_x=e^{xH/2}\),
\(w=(1-\xi)t/\xi\), and \(a=(1,\sgn h)^\top\).
Form the two rectangular matrices
\begin{align*}
 A(h)&=\big[\sqrt{|h|}\,L_t a,\ \sqrt{1-|h|}\,L_{-w}\big],\\
 B(h)&=\big[\sqrt{|h|}\,L_{-t} a,\ \sqrt{1-|h|}\,L_w\big].
\end{align*}
They satisfy \(A(h)B(h)^\dagger=K_t(h)\). Symmetry of \(h\) yields
\begin{equation}\label{eq:balanced}
 \E AA^\dagger=(1-\xi)e^{tH}+\xi e^{-wH}
       \preceq(1+Ct^2/\xi)I,\qquad
 \E BB^\dagger\preceq(1+Ct^2/\xi)I .
\end{equation}
The first-order terms cancel, \(t,w=o(1)\), and
\((1-\xi)t^2+\xi w^2=O(t^2/\xi)\).

Test~\eqref{eq:noncomm} between two unit vectors. Apply the tensor
product of the \(A^\dagger\)'s to the left vector and that of the
\(B^\dagger\)'s to the right. The middle operator with factor
\(I-2R(z)/p_0\) is a pointwise contraction. Cauchy--Schwarz in the
integral and independence in~\eqref{eq:balanced} give
\[
 \opn{I-2\mathcal D_t/p_0}
 \le(1+Ct^2/\xi)^N\le1+C'Nt^2/\xi .
\]
Consequently the Hermitian part of \(\mathcal D_t\) is bounded below by
\(-Cp_0Nt^2 I/\xi\). Since
\(Nt^2/\xi=O(n^{-1/4}L^{5/2})=o(\tau)\),
\begin{equation}\label{eq:inverse}
 \opn{(I+\mathcal D_t/\lambda)^{-1}}\le2.
\end{equation}
This uses a lower bound on the smallest singular value from the Hermitian
part. Similarity alone would only preserve the eigenvalues.

\topic{The two endpoint blocks}
Let \(F_*=[N]\) and let \(\Pi_F\) project onto the block indexed by \(F\).
Then
\begin{equation}\label{eq:endpoint}
 \Frob{\Pi_{F_*}\mathcal D_t}^2
 =\Frob{\mathcal D_t\Pi_\varnothing}^2
 =\sum_F e^{2t|F|}\Frob{\widehat D_F}^2\le M .
\end{equation}
The last inequality follows by Bessel's inequality for products of
\(1,h/\sqrt{1-\eta}\), since \(e^{2t}(1-\eta)\le1\).
The quantity in~\eqref{eq:parity} is the absolute trace of the
\((F_*,\varnothing)\) block of \(f_\lambda(\mathcal D)\), with the
two copies of the matrix space identified. Similarity multiplies this
block by \(e^{tN}\) and gives
\[
 W f_\lambda(\mathcal D)W^{-1}
  =\mathcal D_t(I+\mathcal D_t/\lambda)^{-1}\mathcal D_t.
\]
This is a rational identity for the transformed operator. We apply no
singular-value calculus to the non-self-adjoint \(\mathcal D_t\).
Equations~\eqref{eq:inverse} and~\eqref{eq:endpoint} bound the
transformed block trace by \(2M\). Multiplication by \(e^{-tN}\)
proves~\eqref{eq:parity}.
\end{proof}

\subsection{Comparing the two heavier sectors}\label{sec:heavy}
Use the one-site cylinder \(E=\{z_i\text{ in class }\alpha\}\) of
\eqref{eq:r}. Retain \(p_0,l,u\) as defined there, put
\(\lambda=p_0\tau\), and write \(\theta=\sgn h_i\) on \(E\).
Use the other \(N=n-1\) physical signs \(s\) to index both sectors,
so the \(i\)-th physical sign is \(+\sigma(s)\) or \(-\sigma(s)\).
The symbol \(\E_s\) denotes the uniform average over these \(d\) strings.
For a matrix field \(D(z)\), define the unnormalized average
\[
 \mathbb E_{s,E}D=\E\left[\one_E\prod_{j\ne i}(1+s_j h_j)D(z)\right].
\]
With \(s\) distinguishing the discrete averages from the columns
in~\eqref{eq:paired}, write
\begin{equation}\label{eq:five}
 \begin{gathered}
 A_s=\mathbb E_{s,E}P_z,\qquad H_s=\mathbb E_{s,E}(|h_i|P_z),\\
 B_s=\mathbb E_{s,E}Q_z,\qquad K_s=\mathbb E_{s,E}(|h_i|Q_z),\qquad
 J_s=\mathbb E_{s,E}(v_i R_z).
 \end{gathered}
\end{equation}
Then \(lA_s\preceq H_s\preceq A_s\preceq p_0 I\), and the same holds
for \(B_s,K_s\). Put
\[
 T_E=\E_s\Tr(A_s^2+B_s^2),\qquad
 F_E=\E_s\big[\calF_\lambda(A_s)+\calF_\lambda(B_s)\big].
\]
Orthogonality identifies \(T_E\) with the sum of the two one-site
quantities \(\mathcal D_{\{i\}}^0\) in~\eqref{eq:conditional}, giving
\begin{equation}\label{eq:TE}
 T_E\poly p_0 q_E\,n^{-1}l^{-2}.
\end{equation}
Lemma~\ref{lem:parity} applies to \(A_s,B_s\). Integrating
\(\one_E P_z\) or \(\one_E Q_z\) in the \(i\)-th coordinate first gives
a positive field bounded by \(p_0 I\), with integral squared Frobenius
norm at most \(p_0 q_E\).

Scale the column operators of Section~\ref{sec:band} by \(\sqrt d\),
calling them \(X,Y\). Then
\[
 C_E=YX^\dagger,\qquad \Frob{Y-UX}^2\le d\epsilon q_E .
\]
The respective diagonal blocks of \(XX^\dagger,YY^\dagger,C_E\) are
\begin{equation}\label{eq:diagonal}
 A_s+\theta\sigma(s)H_s,\qquad
 B_s-\theta\sigma(s)K_s,\qquad J_s .
\end{equation}
Here the diagonal of \(C_E\) comprises exactly the difference set
\(\{i\}\). Write \(D_+\) for the block projection selecting
\(\theta\sigma(s)=1\), and \(D_-\) for the complementary choice,
using the appropriate copy of the index space.

\begin{lemma}[Conditional spectral mass]\label{lem:F}
The conditional quantities satisfy
\begin{equation}\label{eq:F}
 F_E\poly p_0q_E\, l^{-2} n^{-5/4}.
\end{equation}
\end{lemma}
\begin{proof}
We first show
\begin{equation}\label{eq:heavy}
 \E_s\one_{\theta\sigma=1}\calF_\lambda(A_s+H_s)
 \le d^{-1}\calF_\lambda(C_E D_+)
      + C\sqrt{\epsilon q_E\lambda F_E}.
\end{equation}
Let \(Z\) be block diagonal, with blocks \(A_s+H_s\) on the selected
indices and zero elsewhere. Set \(D=f_\lambda'(Z)\). Since \(f_\lambda\)
is increasing and convex, the singular-value trace inequality and
the scalar tangent bound give
\begin{equation}\label{eq:tangent}
 \calF_\lambda(C_E D_+)
 \ge \operatorname{Re}\Tr(DU^\dagger C_E D_+)
     -\Tr(DZ-f_\lambda(Z)).
\end{equation}
Indeed the first trace is bounded above by the sum of matched products
of the sorted singular values of \(C_E D_+\) and the eigenvalues
\(f_\lambda'(\lambda_j(Z))\). Apply the scalar tangent inequality to
each pair.

Replacing \(Y\) by \(UX\) in that trace gives \(\Tr DZ\). The absolute
error is at most
\[
 \Frob{Y-UX}\sqrt{\Tr D^2 XX^\dagger}
 \le 2\sqrt{d\epsilon q_E\,\lambda\Tr f_\lambda(Z)}.
\]
Here \(D\) is supported on the selected diagonal blocks, so
\(\Tr D^2XX^\dagger=\Tr D^2 Z\).
The derivative \(f_\lambda'(x)=\lambda[1-(1+x/\lambda)^{-2}]\)
satisfies \(x f_\lambda'(x)^2\le4\lambda f_\lambda(x)\).
Also \(A_s+H_s\preceq2A_s\), hence sorted eigenvalue comparison gives
\(\Tr f_\lambda(Z)\le4dF_E\). Divide~\eqref{eq:tangent} by \(d\)
to obtain~\eqref{eq:heavy}. Applying the same argument to \(X-U^\dagger Y\)
gives its other version with \(B_s+K_s\), \(\theta\sigma=-1\),
and \(C_E^\dagger D_-\).

Now \(g(x)=f_\lambda(\sqrt x)\) is increasing and concave with
\(0\le g'(x)\le1\). Pinching \((C_E D_+)^\dagger C_E D_+\) by its string
blocks increases the trace of \(g\), since the resulting eigenvalues
are doubly stochastic averages in the eigenbases of the blocks.
Each retained diagonal block equals \(J_s^\dagger J_s\) plus a
positive contribution from the off-diagonal blocks. The trace
increment is at most the trace of that contribution by sorted eigenvalue
monotonicity and the scalar Lipschitz bound. Thus
\begin{equation}\label{eq:pinching}
 d^{-1}\calF_\lambda(C_E D_+)
 \le\E_s\one_{\theta\sigma=1}\calF_\lambda(J_s)+r_E,
\end{equation}
and the reverse-side estimate uses the complementary indices.

For any unit right and left singular vectors \(x,y\) of \(J_s\), the
associated singular value is at most
\(u\sqrt{\ip x{A_s x}\ip y{B_s y}}\) by the column formula in
\eqref{eq:five}. Use the arithmetic mean, \(f_\lambda(ut)\le u f_\lambda(t)\),
and scalar Jensen in the two eigenbases. Summation over singular
directions gives
\begin{equation}\label{eq:J}
 \calF_\lambda(J_s)\le
 \tfrac u2\big[\calF_\lambda(A_s)+\calF_\lambda(B_s)\big].
\end{equation}

Sum~\eqref{eq:heavy} and its reverse-side version. By
\(H_s\succeq l A_s\), \(K_s\succeq l B_s\), and
\(f_\lambda((1+l)x)\ge(1+l)f_\lambda(x)\), the left side is at least
\[
 (1+l)F_E/2-Cn^{-20}p_0q_E .
\]
Here Lemma~\ref{lem:parity} replaces the choice of half the strings on
each side by half the corresponding spectral mass. Equations
\eqref{eq:pinching} and~\eqref{eq:J} bound the right side by
\(uF_E/2+2r_E+C\sqrt{\epsilon q_E\lambda F_E}\).
Selecting the heavier blocks on opposite sides leaves the gap
\((1+l-u)/2\ge l/2\). Absorbing the square-root term gives
\begin{equation}\label{eq:FG}
 F_E\le C\left(\frac{n^{-20}p_0q_E}{l}
       +\frac{r_E}{l}+\frac{\epsilon q_E\lambda}{l^2}\right).
\end{equation}
Use~\eqref{eq:r}, \(l\ge n^{-1/4}L^{-2}\),
\(\lambda=p_0 n^{-1/4}L^4\), and \(\epsilon\poly n^{-1}\).
After division by \(p_0 q_E l^{-2}\) the last two terms are both at most
\(n^{-5/4}\) up to fixed logarithmic powers. The zero-mass case is
immediate. This proves~\eqref{eq:F}.
\end{proof}

\subsection{Separating the two norm estimates}\label{sec:discard}
\begin{proof}[Proof of~\eqref{eq:split}]
For each \(J_s\), let \(L_s\) project onto the eigenvalues of \(A_s\)
at most \(\lambda\), and \(R_s'\) onto the corresponding low spectrum
of \(B_s\). Keep \(R_s'J_s L_s\). The argument for~\eqref{eq:J}
applied to the restricted singular vectors with the square function,
together with \(x^2\le2f_\lambda(x)\) for \(0\le x\le\lambda\), gives
\begin{equation}\label{eq:low}
 \E_s\Frob{R_s'J_s L_s}^2\le C u^2 F_E .
\end{equation}
For the discarded part we have
\begin{equation}\label{eq:high}
 \E_s\trn{J_s-R_s'J_s L_s}\le C u\sqrt{q_E T_E/\lambda}.
\end{equation}
Indeed the column factorization inside~\eqref{eq:five} and
Cauchy--Schwarz give
\[
 \trn{J_s(I-L_s)}
 \le u\sqrt{\Tr B_s\,\Tr((I-L_s)A_s)} .
\]
Now \(\Tr((I-L_s)A_s)\le\Tr A_s^2/\lambda\) and
\(\E_s\Tr B_s=q_E\). The other side is bounded in the same way.

Return the retained blocks to their original positions in
\(d^{-1}C_\Omega\), and keep every difference set of size at least
three. Call the resulting matrix \(G_0\) and the remaining matrix
\(H_0\). Distinct singleton differences use disjoint entries, while at
each site at most \(O(L)\) classes overlap. For a block diagonal
matrix the normalized squared Frobenius norm and the normalized trace
norm sum the corresponding block quantities with weights \(1/d\).
Thus~\eqref{eq:multi}, \eqref{eq:low}, and~\eqref{eq:F} give
\begin{align*}
 d\Frob{G_0}^2
 &\poly n^{-2}q+
 n^{-5/4}\sum_{i,\alpha}b_\alpha^2 p_\alpha^*q_{E_{i\alpha}}\\
 &\le n^{-2}q+n^{-5/4}B_2 q\poly n^{-7/4}q .
\end{align*}
In this sum \(E_{i\alpha}\) specifies just the indicated site.
For the discarded matrix, the triangle inequality,
\eqref{eq:high}, and~\eqref{eq:TE} give
\[
 \trn{H_0}\poly n^{-3/8}\sum_{i,\alpha} b_\alpha q_{E_{i\alpha}}
 \le n^{-3/8}B_1 q\poly n^{-1/8}q .
\]
The last steps use~\eqref{eq:counts}. This proves
Proposition~\ref{prop:split}.
\end{proof}

\section{From aligned columns to a Schatten estimate}\label{sec:layers}
\begin{proof}[Proof of Lemma~\ref{lem:row}]
The set \(\calG\) and its band tail were established in
Sections~\ref{sec:typical} and~\ref{sec:band}. We prove~\eqref{eq:row}
for \(p=n/L\). Write \(W=U|W|\), extending the polar factor to a unitary \(U\)
that maps \(\ker W\) onto \(\ker W^\dagger\). For each positive singular value \(x\) of
\(\calT_zW\), let \(a,b\) be paired unit right and left singular vectors.
Use measurable singular bases, for example by projecting a fixed
ordered basis onto each spectral subspace and orthonormalizing in order.
Set
\[
 u=J\psi_+\otimes a,\qquad w=J\psi_-\otimes b .
\]
Let \((e_j)_j\) be an orthonormal right singular basis of \(W\) with singular values \(s_j\).
Use \((Ue_j)_j\) as the left basis, including when \(s_j=0\). Write \(u_j,w_j\) for the components of \(u,w\) in these respective bases.
Define
\begin{equation}\label{eq:weights}
 \rho_j=(|u_j|^2+|w_j|^2)/2,\qquad
 \delta_j=|u_j-w_j|^2/2,\qquad
 R=\sum_j \rho_j (s_j/x)^p .
\end{equation}
The sum of the two unprojected squared column norms is two, so
\(\sum_j\rho_j\le1\). Also \(\delta_j\le2\rho_j\) and
\[
 \sum_j(s_j/x)(\rho_j-\delta_j)=1 ,
\]
by taking the real part of \(\ip w{Wu}=x\).

\topic{Large weighted moments}
When \(R>n^6\), bound \(x^p\) by \(n^{-6}\sum_j \rho_j s_j^p\).
For each fixed input singular direction, summing over the orthonormal
right output vectors \(a\) and integrating over \(z\in\calG\)
bounds the sum of the corresponding \(|u_j|^2\) by \(C/d\), since
\(\E\ket{J\psi_+}\!\bra{J\psi_+}\preceq CI/d\).
The left side works identically. These singular values therefore cost
at most \(Cn^{-6}\norm W_p^p/d\) in the integral.

\topic{Alignment on the remaining vectors}
If \(R\le n^6\), weighted H\"older and
\((\rho_j-\delta_j)_+\le\rho_j-\delta_j/2\) give
\begin{equation}\label{eq:holder}
 1\le R^{1/p}\left(\sum_j(\rho_j-\delta_j)_+\right)^{1-1/p}
 \le n^{6/p}\left(1-\tfrac12\sum_j\delta_j\right)^{1-1/p}.
\end{equation}
In the first step the ratio
\((\rho_j-\delta_j)_+/\rho_j\) belongs to \([0,1]\), with zero
assigned at \(\rho_j=0\). Thus
\(\norm{Uu-w}^2=2\sum_j\delta_j=O(L/p)\).
Restoring both band tails leaves a bound \(O(L^2/n)\), as required
in~\eqref{eq:alignment}. The unitary \(U\) is common to every vector.

We also need input spectral mass at a level close to \(x\). Since
\(\sum_j(s_j/x)\rho_j\ge1\), while
\[
 \sum_{s_j/x>1+40L/p}(s_j/x)\rho_j
 \le n^6(1+40L/p)^{1-p}=o(1/p),
\]
splitting the remainder at \(1-1/p\) gives
\begin{equation}\label{eq:mass}
 \sum_{s_j\ge(1-1/p)x}\rho_j\ge c_2/L.
\end{equation}
In fact, if that mass is \(b\), the first moment is at most
\(1-1/p+(40L+1)b/p+o(1/p)\).

\topic{Summing spectral layers}
Group the remaining output singular values by
\(e^{k/p}\le x<e^{(k+1)/p}\), \(k\in\mathbb Z\).
Let \(D_k\) project onto the right singular directions of \(W\) with
\(s_j\ge e^{(k-2)/p}\) and set \(r_k=\rank D_k\).
For large \(p\), \(e^{(k-2)/p}\le(1-1/p)x\). Hence
\eqref{eq:mass}, the bound on \(\sum_j\delta_j\), and the restored
tails imply for each contributing pair
\begin{equation}\label{eq:pair}
 \operatorname{Re}\ip{\psi_-\otimes b}{UD_k(\psi_+\otimes a)}
 \ge c_3/L .
\end{equation}
Indeed the truncated real pairing is the sum of \(\rho_j-\delta_j\)
over the directions in \(D_k\).

Within a layer stack the \(a,b\) as columns of \(A_z,B_z\), using zero
columns off \(\calG\) or for an empty layer. Denote the integrated
column count by \(q_k\). These families satisfy~\eqref{eq:alignment}.
Pair the decomposition~\eqref{eq:split} with \(UD_k\).
Its operator norm is at most one and its Frobenius norm is
\(\sqrt{r_k}\), so~\eqref{eq:pair} gives
\begin{equation}\label{eq:absorb}
 c_3 q_k/L
 \le\sqrt{r_k}\big(C L^C n^{-7/4}q_k/d\big)^{1/2}
       +C L^C n^{-1/8}q_k .
\end{equation}
The last term is \(o(q_k/L)\) uniformly over layers. Absorbing it
gives \(q_k\poly n^{-7/4}r_k/d\).
Each layer contributes at most \(e^{k+1}q_k\) to the integral. A fixed
positive input singular value \(s\) costs
\[
 \sum_{k:\ e^{(k-2)/p}\le s} e^{k+1}\le C s^p .
\]
Summing the layers and including the large weighted moments proves
\eqref{eq:row}. Using~\eqref{eq:baseline} alone in the pairing would
give the independent exponent \(3/2\).
\end{proof}

\par\medskip
\pdfbookmark[1]{References}{bibliography}

\end{document}